\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=28mm]{geometry}
\usepackage{xcolor}
\usepackage{xurl}
\definecolor{darkblue}{rgb}{0,0,0.55}
\usepackage[hypertexnames=false,colorlinks=true,linkcolor=darkblue,citecolor=darkblue,urlcolor=darkblue,filecolor=darkblue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\DeclareMathOperator{\tr}{tr}

\newcommand{\R}{\mathbb R}
\newcommand{\cF}{\mathcal F}
\newcommand{\cP}{\mathcal P}
\newcommand{\cM}{\mathcal M}

\newcommand{\one}{\mathbf 1}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\allowdisplaybreaks[1]
\title{Cost-preserving globally thin spanning trees\\and exact edge marginals\thanks{%
\textbf{AI disclosure.} The main result and the write-up were obtained by GPT-Astra 6.3 in response to
prompts from Jannis Blauth and Rico Zenklusen (both at ETH Zurich).
All formal statements have been formalized in Lean~4 by GPT-Astra 6.3.
The Lean formalization is available at
\href{https://github.com/JannisBl/cost-preserving-thin-trees/tree/v1.0}
{github.com/JannisBl/cost-preserving-thin-trees},
version \texttt{v1.0}.}}
\author{}
\date{}

\begin{document}
\maketitle
\vspace{-4.5em}
\begin{abstract}
Given a rational point $x$ of the spanning tree polytope, we
deterministically construct in polynomial time a distribution
with edge marginals $x$ supported on globally $C$-thin spanning
trees, for an absolute constant $C$. We first show how to round
$x$ within its minimal face without increasing a given linear
cost. To this end, we follow the framework of Blauth and
Zenklusen~\cite{BZ}, which reduces such cost-preserving rounding
to two rounding problems without cost: finding a thin spanning tree
in a prescribed face of the spanning tree polytope, and finding a
thin independent set that retains a constant fraction of a
nonnegative prize. We solve both problems for globally thin trees.
For the first, we adapt the approach of OpenAI~\cite{OpenAI} for
constructing strong thin trees so that the resulting tree lies in
the prescribed face. For the second, we give a deterministic
construction that works for an arbitrary matroid and retains any
prescribed fraction less than one of the prize.
\end{abstract}

\section{Introduction and the reduction to two rounding theorems}\label{sec:intro}

Let $G=(V,E)$ be a connected undirected graph and let
$Q=\operatorname{conv}\{\chi^T:T\text{ is a spanning tree }\allowbreak\text{of }G\}$.
For $S\subseteq V$, let $E(S)$ and $\delta(S)$ denote the edges
with both endpoints and exactly one endpoint in $S$, respectively.
For $x\in\R^E$ and $D\subseteq E$ write $x(D)=\sum_{e\in D}x_e$.
For $x\in Q$ let $F_Q(x)$ be the minimal face of $Q$ containing $x$. An edge set $H$ is \emph{globally $C$-thin}
with respect to $x$ if
\[
         |H\cap\delta(S)|\le C x(\delta(S))
                   \qquad(\varnothing\ne S\subsetneq V).
\]
The same set must satisfy all these inequalities.

\begin{theorem}[Cost-preserving globally thin trees]\label{thm:cost}
There is an absolute constant $C$ such that for every $x\in Q$
and $c\in\R^E$ there is a globally $C$-thin spanning tree $T$
with respect to $x$ satisfying
\[
             \chi^T\in F_Q(x)
             \qquad\text{and}\qquad
             c(T)\le c^\top x .
\]
For rational $x$ and $c$ such a tree can be found deterministically
in polynomial time.
\end{theorem}

\begin{corollary}[Exact edge marginals]\label{cor:marginals}
Let $C$ be the constant in Theorem~\ref{thm:cost}. For every
$x\in Q$ there are globally $C$-thin spanning trees
$T_1,\ldots,T_k$ with respect to $x$, with $\chi^{T_i}\in F_Q(x)$,
and positive real
numbers $\lambda_1,\ldots,\lambda_k$ such that
\[
  k\le\max\{1,|E|\},\qquad
  \sum_{i=1}^k\lambda_i=1,\qquad
  \sum_{i=1}^k\lambda_i\chi^{T_i}=x.
\]
For rational $x$ such a distribution with rational coefficients
can be found deterministically in polynomial time.
\end{corollary}

We measure running times in the binary encoding length of the
input. Theorem~\ref{thm:cost} allows signed costs. In particular,
taking $c=-p$ for any rational prize vector $p\ge0$ gives a globally thin tree
in $F_Q(x)$ with $p(T)\ge p^\top x$.

\subsection{Approach}

Constant-thin spanning trees with respect to $x$ can already be
constructed in polynomial time~\cite{OpenAI}. The difficulty in
Theorem~\ref{thm:cost} is to obtain such a tree without
increasing the cost $c^\top x$. We follow the framework of Blauth
and Zenklusen~\cite{BZ}, which reduces exact cost preservation to
two rounding problems.

The reduction rests on Lagrangian duality. Minimize $c^\top z$
over $F_Q(x)$ subject to the thinness constraints relaxed by a
factor of two, and let $z^*$ be an optimal solution. Dualizing the
relaxed constraints turns the cost $c$ into a combined objective
$c+p$ with a nonnegative prize vector $p$, and $z^*$ minimizes
$c+p$ over $F_Q(x)$. Since $c+p$ is constant on the minimal face
$F_Q(z^*)$, every spanning tree $T$ with $\chi^T\in F_Q(z^*)$ has
the same combined value as $z^*$. Complementary slackness gives
$p^\top z^*=2p^\top x$. Hence it suffices to find such a tree that
is thin with respect to $z^*$ and collects at least half of the
prize $p^\top z^*$, because then $p(T)\ge p^\top x$ and therefore
$c(T)\le c^\top x$. Thinness with respect to $z^*$ implies
thinness with respect to $x$ up to a factor of two.

Thus we need a thin tree in a prescribed face that retains a
constant fraction of a nonnegative prize. Matroid augmentation
splits this task further. It suffices to find, separately, a thin
tree in the face and a thin forest that is independent in the
matroid of this face and retains a constant fraction of the prize.
Extending the forest to a tree of the face using only edges of the
thin tree keeps the prize and adds the two thinness factors. These
two problems are exactly the two ingredients stated next. The
first one is a face-preserving version of the strong thin tree
construction of OpenAI~\cite{OpenAI}. In the second one, the face
constraint is encoded in the matroid, so we state it for an
arbitrary matroid.

\subsection{The two ingredients and the face matroid}

For $z\in Q$ let $\cM_z$ denote the refinement of the graphic
matroid whose base polytope is $F_Q(z)$. Its bases are precisely
the trees in that face. This matroid has a polynomial-time
independence oracle by \cite[Lemma~A.1]{BZ}. We give the graphic
construction in Section~\ref{sec:product}. Every $z\in Q$ satisfies
$z(\delta(S))\ge1$ for every nontrivial cut, since every spanning
tree crosses it. Moreover, $z$ belongs to the base polytope of
$\cM_z$. Thus we can apply Theorem~\ref{thm:prize} below with
$x=z$ and $\cM=\cM_z$. The resulting set is a forest extendible
to a tree of $F_Q(z)$.

We state the two ingredients here and prove them in
Sections~\ref{sec:face} and~\ref{sec:prize}, respectively.

\begin{theorem}[Face-preserving globally thin tree]\label{thm:face}
There is an absolute constant $C_{\rm f}$ such that for every
$x\in Q$ there is a spanning tree $T$ with
\begin{align}
 \chi^T&\in F_Q(x),\label{eq:face}\\
 |T\cap\delta(S)|&\le C_{\rm f}x(\delta(S))
   &&(\varnothing\ne S\subsetneq V).\label{eq:thin}
\end{align}
For rational $x$ such a tree can be found deterministically in
polynomial time.
\end{theorem}

Let $P(\cM)$ be the convex hull of the incidence vectors of
independent sets of a matroid $\cM$ on $E$.

\begin{theorem}[Deterministic approximate prize preservation]\label{thm:prize}
For every $0<\eta<1$ there is a constant
$C_{\rm p}(\eta)=O(\eta^{-20})$ with the following property. Let
$x\in P(\cM)$ satisfy $x(\delta(S))\ge1$ for every
$\varnothing\ne S\subsetneq V$, and let $p\in\R^E_{\ge0}$.
There is an independent set $I$ of $\cM$ with
\begin{align*}
 p(I)&\ge(1-\eta)p^\top x,\\
 |I\cap\delta(S)|&\le C_{\rm p}(\eta)x(\delta(S))
                 &&(\varnothing\ne S\subsetneq V).
\end{align*}
For rational data, a deterministic algorithm with an independence
oracle for $\cM$ finds such a set in time polynomial in the input
length and $1/\eta$, counting each oracle call as one operation.
The implicit constant is absolute.
\end{theorem}

The two ingredients are proved independently. Our proof of
Theorem~\ref{thm:prize} in Section~\ref{sec:prize} needs a globally
thin spanning tree, but not one in a prescribed face. We obtain it
from the thin and cheap rounding of OpenAI~\cite[Corollary~7.1]{OpenAI}
with zero costs, so it does not rely on Theorem~\ref{thm:face}.

\subsection{From the two ingredients to exact cost preservation}

\begin{proof}[Proof of Theorem~\ref{thm:cost}]
We use Theorem~2.2 of Blauth and Zenklusen~\cite{BZ}. It applies
to a matroid with a polynomial-time independence oracle and a
nonnegative matrix $A$. Its condition~(ii) asks for two
polynomial-time algorithms that work for every refinement $\cM'$
of the matroid and every point $z$ in the base polytope of $\cM'$.
The first returns an independent set $I$ of $\cM'$ with
$p(I)\ge\alpha p^\top z$ for a given prize vector $p\ge0$ and
$A\chi^I\le\beta_1Az+d_1\one$. The second returns a basis $B$ of
$\cM'$ with $A\chi^B\le\beta_2Az+d_2\one$. Under this condition,
\cite[Theorem~2.2]{BZ} yields, for every cost vector $c$, a basis
$T$ of the matroid with $c(T)\le c^\top x$ and
$A\chi^T\le\frac{\beta_1+\beta_2}{\alpha}Ax+(d_1+d_2)\one$.

We take the matroid $\cM_x$ and the matrix $A$ whose rows are the
incidence vectors of all nontrivial cuts of $G$. A basis $T$ of
$\cM_x$ is a spanning tree with $\chi^T\in F_Q(x)$, and
$A\chi^T\le C\,Ax$ states that $T$ is globally $C$-thin with
respect to $x$. To verify condition~(ii), let $\cM'$ be a
refinement of $\cM_x$ and let $z$ lie in its base polytope. This
base polytope is a face of $Q$ containing $z$, so it contains
$F_Q(z)$. Hence the tree given by Theorem~\ref{thm:face} for $z$
is a basis of $\cM'$, which gives the second algorithm with
$\beta_2=C_{\rm f}$ and $d_2=0$. Theorem~\ref{thm:prize} with
$\cM=\cM'$, $x=z$ and $\eta=1/2$ gives the first algorithm with
$\alpha=1/2$, $\beta_1=C_{\rm p}(1/2)$ and $d_1=0$. Consequently
\cite[Theorem~2.2]{BZ} gives the desired tree with
$C=2(C_{\rm f}+C_{\rm p}(1/2))$.

It remains to make the algorithm polynomial, since $A$ has
exponentially many rows. The proof of \cite[Theorem~2.2]{BZ}
calls the proof of \cite[Theorem~2.1]{BZ} in
\cite[Section~3.1]{BZ}. There, one solves the linear
program~(4) of~\cite{BZ}, which in our setting reads
$\min\{c^\top z : z\in F_Q(x),\ Az\le 2Ax\}$, and uses the
optimal dual multipliers of the constraints $Az\le 2Ax$ to define
the prize vector. We replace these constraints by the edge bounds
$z_e\le 2x_e$ for all $e\in E$, and define the prize vector
$p\ge0$ as their optimal dual multipliers. The argument
in~\cite[Section~3.1]{BZ} uses only three properties of the
replaced constraints, where $z^*$ denotes an optimal solution of
the modified program. First, $x$ is feasible, which holds since
$x\ge0$. Second, $p^\top z^*=2p^\top x$, which follows from
complementary slackness, $p_e(z^*_e-2x_e)=0$ for all $e\in E$.
Third, $Az^*\le 2Ax$, which holds since $z^*\le 2x$ and $A$ is
nonnegative. Hence the argument goes through unchanged.

The modified program and its dual can be solved in polynomial
time using polynomial-size extended formulations for the spanning
tree polytopes in the decomposition of $F_Q(x)$ from
Section~\ref{sec:product}. Since $\eta=1/2$ is fixed in
Theorem~\ref{thm:prize}, the entire algorithm is deterministic and
runs in polynomial time.
\end{proof}

\subsection{From exact cost preservation to exact marginals}

\begin{proof}[Proof of Corollary~\ref{cor:marginals}]
Apply the argument of Blauth and Zenklusen~\cite[proof of
Corollary~B.1]{BZ} to the family of globally $C$-thin spanning
trees in $F_Q(x)$ with respect to $x$, using Theorem~\ref{thm:cost}
for the cost guarantee. To obtain the support bound, take a basic feasible
solution of the resulting linear program. If $|V|\ge2$, summing
the edge marginal equations gives $|V|-1$ times the normalization
equation, since every spanning tree has $|V|-1$ edges. Hence the
rank is at most $|E|$. If $|V|=1$, the empty tree suffices.
\end{proof}

\section{Proof of the face-preserving thin tree theorem}\label{sec:face}

Our proof of Theorem~\ref{thm:face} follows the approach of
OpenAI~\cite[Sections~3--6]{OpenAI}. In each step they select
at most slightly more than half the edges of every cut so that
the selected edges still contain almost half as many edge-disjoint
spanning trees as before. To preserve the face we need to
maintain a packing of spanning trees in each of several
contracted graphs, whereas the cuts we want to control are those
of the original graph. The main new ingredient is a way to refine
the decomposition into contracted graphs so that a single
auxiliary quadratic form on the original vertex set suffices
for all of them.

Recall that $Q$ is described by nonnegativity, $x(E)=|V|-1$, and
$x(E(S))\le |S|-1$ for all nonempty $S\subseteq V$.
Hence \eqref{eq:face} requires that $T$ use only edges in the support
of $x$ and that $T[S]$ be connected whenever $x(E(S))=|S|-1$.
We call such a nonempty set $S$ \emph{tight}.

To appreciate the difficulty of obtaining both guarantees, consider
a single nontrivial tight set $U$. To satisfy its tight constraint
we can find a spanning tree in $G[U]$ and one in $G/U$ and take
their union. What can we say about the thinness of this union if
both trees are thin in their respective graphs? Consider a cut
$\delta(S)$ with $\varnothing\ne S\subsetneq U$. In $G/U$ we have
lost the distinction between edges leaving $U$ at a vertex in $S$
and those leaving $U$ at a vertex in $U\setminus S$. In particular,
a bound on the degree of the contracted vertex only gives us a bound
in terms of $x(\delta(U))$, which may be arbitrarily large compared
to $x(\delta(S))$. This issue already arises for a single contraction.

\paragraph{Our approach.}
We start with a collection of edge-disjoint spanning trees, where
we allow several distinguishable copies of an edge. Each tree
satisfies \eqref{eq:face}, and their average is dominated by $2x$.
Our main step takes a collection of $t$ trees and finds almost $t/2$
trees among their edges, using at most slightly more than half of
the edges across \emph{every} cut. We can iterate this step because
the relative error decreases as an inverse power of $t$.

There are two requirements on the edges that we keep in such a step.
We need an upper bound on how many of them cross each cut of $G$.
At the same time we need lower bounds on how many of them cross each
partition in each of the contracted graphs. We encode these two types
of requirements in different coordinates of a single vector per edge
and apply a rank-one matrix discrepancy theorem. In this way the
\emph{same} choice of edges satisfies both requirements.

The crucial point is to obtain sufficiently short vectors. For the
coordinates corresponding to a contracted graph we can do this using
the packing of trees in that graph. For the coordinates corresponding
to $G$ we construct an auxiliary quadratic form. We first derive the theorem
from two bounds on this form and then construct it.

\subsection{The spanning tree problems defining the face}\label{sec:product}

We delete all edges with $x_e=0$. Tight sets can be found in
polynomial time by minimum cuts. In each current graph maximize
$x(E(W))-|W|$ with two specified distinct vertices inside $W$
and a third outside, trying all triples and testing for value
$-1$. This is a maximum closure problem. Give each edge node
weight $x_e$ and require its two endpoint nodes, of weight $-1$
each. Join the source to positive nodes and negative nodes to
the sink with capacities equal to their absolute weights. Use
arcs of capacity larger than the sum of absolute weights for
implications and forced memberships. A minimum cut maximizes the
weight of the closed set on the source side.

If $U$ is a proper tight set with
$|U|\ge2$, the face defined by its tight constraint is the Cartesian
product of the spanning tree polytopes of $G[U]$ and $G/U$.
Indeed, every spanning tree on this face restricts to a tree on $U$
and projects to a tree in $G/U$. Conversely, we can combine any two
such trees. We discard loops after a contraction and keep parallel
edges distinct.

Apply this operation recursively to the two graphs, always using
the restriction of $x$ to the corresponding edge set. At termination
all coordinates are positive and all proper nonsingleton set
inequalities in each graph are strict. Hence $x$ is in the relative
interior of the resulting product. This proves that the product
describes precisely $F_Q(x)$, including the tight constraints that
we did not explicitly use.

It will be convenient to describe this decomposition by a laminar
family $\cF$ containing $V$ and all singletons. For a nonsingleton
$F\in\cF$, let $\cP_F$ consist of the maximal members of $\cF$
properly contained in $F$. We call them the \emph{children} of $F$.
The graph associated with $F$ has vertex set $\cP_F$ and consists of
the edges in $E(F)$ with endpoints in different children. We refer
to this graph as the \emph{quotient at $F$}. Each edge occurs in
exactly one quotient, namely at the smallest member of $\cF$
containing both its endpoints. We always remember its endpoints
in $G$. In sums indexed by $F$ we only consider nonsingleton
members of $\cF$.

This gives the oracle for $\cM_x$ used in Section~\ref{sec:intro}.
The matroid is the direct sum of the graphic matroids of the
quotients, with the deleted zero coordinates as loops. Independence
is therefore tested by checking acyclicity in each quotient.

We will further restrict our choices by deleting edges and
\emph{refining} the family. More precisely, we may choose a proper
subset $W$ of at least two vertices of a quotient, introduce the
union of the members of $W$ into $\cF$, and replace that quotient
by its subgraph induced by $W$ and the contraction of $W$.
The set we introduce need not be tight for $x$. What matters is
that any choice of a tree in each new quotient still gives a tree
in the old one. We call a spanning tree obtained by combining
quotient trees \emph{compatible} with the current decomposition.
In particular, every compatible spanning tree satisfies \eqref{eq:face}.

\paragraph{Tree packings.}
For rational $q\ge0$ we say that a graph has
\emph{strength at least $q$} if it admits
a fractional packing of spanning trees of total weight $q$ with
unit edge capacities. We use the following form of the spanning
tree packing theorem of Nash-Williams and Tutte.
A graph has strength at least $q$ if and only if every partition
into $k$ nonempty parts has at least $q(k-1)$ edges between parts.
For integral $q$ one can then find $q$ edge-disjoint spanning trees.
The fractional statement follows by scaling by a common
denominator, which we use only for the existence proof.

To find edge-disjoint spanning trees, we use the matroid partition
algorithm~\cite[Theorem~14]{Terao} with one copy of the graphic
matroid per forest. Independence is tested by checking
acyclicity. Thus in a graph $H=(W,D)$ given by explicit edge
copies we can find $b$ edge-disjoint forests of maximum total
size in time polynomial in $|W|+|D|+b$.

We will also use that for $b=\lceil q\rceil$ the union of these
forests retains strength at least $q$ whenever $H$ has strength
at least $q$. Indeed, by the matroid union theorem of
Edmonds~\cite[Theorem~1]{Edmonds}, their total size is
\[
  \min_{U\subseteq D}\bigl(|D\setminus U|+b(|W|-k(U))\bigr),
\]
where $k(U)$ is the number of components of $(W,U)$. For a
minimizer $U$, the forests must therefore use every edge outside
$U$, and each forest must span every component of $(W,U)$ with
edges of $U$. Hence we have $b$ edge-disjoint spanning trees
inside each component and all edges between components.
Project the original fractional packing onto the graph obtained
by contracting these components and prune each
projection to a tree. Combine this packing with $q$ units of
the internal tree packings, for instance by taking the product
of their normalized distributions. This gives the assertion.

Let $m=|E|$ and $n=|V|$, and assume $n\ge2$ as otherwise the result
is immediate. Make $\lfloor 2m x_e\rfloor$ copies of every edge $e$.
Consider any partition of the vertices of a quotient into $k\ge2$
parts. The $x$-value of edges between parts is at least $k-1$,
since the restriction of $x$ belongs to the corresponding spanning
tree polytope. Thus there are at least
\[
                   2m(k-1)-m\ \ge\ m(k-1)
\]
copies between parts. In every quotient we can therefore find $m$
edge-disjoint spanning trees. By combining trees of the same index
we obtain $m$ compatible trees. Their union $A$ satisfies
$|A\cap\delta(S)|/m\le 2x(\delta(S))$ for all $S\subseteq V$.
We generate at most $2m(n-1)$ copies, irrespective of the
denominators of $x$.

\subsection{The two properties needed for halving}

At the beginning of a step let $A$ be the union of the $t$ given
spanning trees $T_1,\ldots,T_t$, using distinct copies of repeated
edges. All counts include multiplicities. Forgetting copy indices,
put $y=t^{-1}\sum_i\chi^{T_i}$. Each $\chi^{T_i}$ lies in $F_Q(y)$
since its coefficient is positive. Conversely, any face containing
all these vectors contains $y$ and hence $F_Q(y)$. In particular,
if the trees lie in $F_Q(x)$, then $F_Q(y)\subseteq F_Q(x)$
without the algorithm needing $x$ as input.

For brevity write $A(S)=|A\cap\delta(S)|$. Fix a vertex $v_0$ and
identify a potential on $V$ vanishing at $v_0$ with a vector in
$\R^{n-1}$. Let $b_{uv}$ be the incidence vector of $uv$ with the
coordinate of $v_0$ removed, and set
\[
        P_{uv}=b_{uv}b_{uv}^{\top},\qquad
        P_A=\sum_{e\in A}P_e .
\]
We use either orientation of an edge. For a symmetric matrix $L$
on this space, let $L(S)=\one_S^\top L\one_S$, where we take the
indicator of the shore avoiding $v_0$. Thus $P_A(S)=A(S)$.
We write $\preceq$ for the positive semidefinite order.

\begin{lemma}[Auxiliary quadratic form]\label{lem:form}
For all sufficiently large $t$, given $G$ and the list of trees,
we can construct in deterministic polynomial time a system of
quotients, a set $A_1\subseteq A$ of retained copies and a rational
positive semidefinite matrix $L$ with the following properties.
\begin{enumerate}
\item In each quotient the retained copies are the union of $b$
edge-disjoint spanning trees, where $1\le b\le t$ and
$b\ge t-205t^{7/8}$. Any choice of one spanning tree per retained
quotient combines without repeated original edges to a spanning
tree with incidence vector in $F_Q(y)$. We also return $b$
edge-disjoint trees in this face with union $A_1$.
\item $L(S)\le22 A(S)$ for every $S\subseteq V$.
\item $L\succeq \frac12 t^{1/12} P_e$ for every $e\in A_1$.
\end{enumerate}
\end{lemma}

To interpret the last two properties, notice that the last one
bounds the squared difference of the potentials at the endpoints
of \emph{each} edge in $A_1$ by $2t^{-1/12}$ times the energy of
the potential under $L$. We only need to bound this energy from
above on cut indicators. Allowing ourselves to choose $L$ subject
to this weaker upper bound is important in the construction.

\subsection{Halving the packing}\label{sec:halving}

We use the following consequence of the rank-one matrix discrepancy
theorem of Ezeunala and Jiang~\cite[Theorem~1.1]{EJ}. Their bound
has constant $13$. We only need constant $40$ for matrices
$H_e=v_ev_e^\top$ with rational $v_e$. One can deterministically find
signs $\sigma_e\in\{-1,1\}$ in polynomial time such that
\begin{equation}\label{eq:signing}
 \left\|\sum_e\sigma_e H_e\right\|
 \le 40\left\|\sum_e H_e^2\right\|^{1/2}.
\end{equation}
Here and below matrix norms are operator norms. In particular, for
$\sum_e H_e\preceq I$ and $\|v_e\|^2\le\alpha$,
the right-hand side is at most $40\sqrt\alpha$, since
$H_e^2=\|v_e\|^2 H_e$.

Take $A_1$ and $L$ from Lemma~\ref{lem:form}.
Set $M=P_A+L$ and choose an invertible $W_0$ with $W_0 M W_0^\top=I$.
The vectors $W_0 b_e$ for $e\in A_1$ have sum of outer products at
most $I$. Moreover, each has squared norm at most $2t^{-1/12}$ by
the last property of the lemma. Hence \eqref{eq:signing} will allow
us to control the cut sizes. To ensure that sufficiently many
compatible spanning trees remain, we will add further coordinates
to these vectors.

\begin{lemma}\label{lem:frame}
Let $b,p\ge1$ be integers and let $H$ be the union of $b$
edge-disjoint spanning trees on $p$ vertices. We can associate
to its edges vectors $u_e\in\R^{p-1}$
such that
\[
 \sum_{e\in E(H)}u_eu_e^\top=I,\qquad
 \|u_e\|^2\le\frac{1+1/b}{b}.
\]
For every partition into $k$ parts, the vectors of edges internal
to the parts span a space of dimension at most $p-k$.
Each coordinate is a rational multiple of the square root of a
nonnegative rational. For any integer $h\ge0$, we can approximate
these coordinates to absolute error $2^{-h}$ by rationals with
numerator and denominator of absolute value at most $2^{h+2}$,
deterministically in time polynomial in the input size and $h$.
\end{lemma}

\begin{proof}
For $p=1$ there are no edges. Otherwise $b\le |E(H)|$.
Denote by $a_e$ the reduced incidence vectors in $H$. We will
rescale each $a_e$ by a positive scalar and then apply the same
invertible transformation to all vectors. This preserves the
asserted dimension bound, which holds for incidence vectors by
summing the ranks within the parts.

For weights $\lambda_e>0$ put $S=\sum_e\lambda_e a_ea_e^\top$.
Choosing $W$ with $WSW^\top=I$ and setting
$u_e=\sqrt{\lambda_e}W a_e$ gives the first equality. It remains
to choose the weights so that the squared norms
$\lambda_e a_e^\top S^{-1}a_e$ are sufficiently small.
Start with all weights equal to one and consider
\[
            \Phi=\log\det S-\frac1b\sum_{e\in E(H)}\log\lambda_e .
\]
By Cauchy--Binet, $\det S$ is the sum over spanning trees of the
products of their edge weights. This sum is at least the geometric
mean of the products for the given $b$ trees. Hence $\Phi\ge0$,
and initially $\Phi\le |E(H)|$.

Whenever the squared norm of some $u_e$ exceeds $(1+1/b)/b$,
multiply $\lambda_e$ by $1-c$, where $c=1/(4b^2)$.
By the matrix determinant lemma the change in $\Phi$ is
\[
 \log(1-c\|u_e\|^2)-\frac1b\log(1-c)
 \le -\frac{c}{b^2}+\frac{c^2}{b}\le-\frac1{8b^4}.
\]
All tests use rational arithmetic. The bound on the number of
updates also bounds the bit lengths of the weights polynomially.
The change of coordinates described below gives the asserted
square roots. Each coordinate has magnitude at most two, so
$h+1$ bisections of $[0,2]$ for its magnitude, followed by
restoring its sign, suffice for both precision bounds.
\end{proof}

Apply Lemma~\ref{lem:frame} to the $b$ trees in each quotient
separately, using a different block of coordinates for each quotient.
Extend $u_e$ by zeros in the other blocks. For $e\in A_1$ let
\[
                 v_e=\frac{1}{\sqrt2}(W_0 b_e,u_e).
\]
Then $\sum_{e\in A_1} v_ev_e^\top\preceq I$, by applying
$(a+b)^2\le2a^2+2b^2$ to the two blocks, and
$\max_e\|v_e\|^2=O(t^{-1/12})$.
We can therefore find a signing with
\[
       \eta:=\left\|\sum_{e\in A_1}\sigma_e v_ev_e^\top\right\|
                   =O(t^{-1/24}).
\]

\paragraph{The upper bound on cuts.}
Write $A^+=\{e\in A_1:\sigma_e=1\}$. Restricting to the first
block and undoing the change of coordinates gives
\[
            P_{A^+}\preceq \tfrac12 P_{A_1}+\eta M .
\]
In particular, $A^+(S)\le(1/2+23\eta) A(S)$ for all $S\subseteq V$.

\paragraph{The lower bound on the number of trees.}
In each quotient the sum of $u_eu_e^\top$ over the edges of $A^+$
is at least $(1/2-\eta)I$. Fix a partition into $k$ parts and
project onto the orthogonal complement of the span of all vectors
of internal edges. This space has dimension at least $k-1$.
Taking the trace after projection, we obtain
\[
  \frac{1+1/b}{b}\cdot
  |\{e\in A^+\text{ in this quotient joining distinct parts}\}|
       \ \ge\ (1/2-\eta)(k-1).
\]
Consequently we can pack at least
$\lfloor(1/2-\eta)b/(1+1/b)\rfloor$ trees in each quotient.
Choose $t'$ to be the largest common packing size subject to
$t'\le\lfloor t/2\rfloor$. This gives
$t'\ge (1/2-O(t^{-1/24}))t$.

\paragraph{Precision.}
All changes of coordinates above can be computed by rational
$LDL^\top$ elimination followed by inverse square roots of the
positive diagonal entries. The triangular factors and their
inverses have polynomial bit length by the determinant bounds
on minors. Each coordinate is thus a rational number times the
square root of a positive rational. Approximate the $v_e$ by
rational vectors $\widehat v_e$ so that
$\sum_e\|\widehat v_e\widehat v_e^\top-v_ev_e^\top\|\le b^{-2}$.
For instance, in dimension $d$ absolute coordinate accuracy
$1/(100 b^2(1+|A|)(1+d))$ suffices by the triangle inequality,
and is obtained by bisection. The rational outer products now
have sum at most $(1+b^{-2})I$ and maximum norm $O(t^{-1/12})$.
Applying \eqref{eq:signing} to these rank-one matrices and adding
the approximation error proves the claimed bound on $\eta$.

\begin{proof}[Proof of Theorem~\ref{thm:face} assuming Lemma~\ref{lem:form}]
Starting with the packing constructed above, replace $A$ by the
union $A'$ of $t'$ compatible trees found in $A^+$. We have
\[
 \frac{A'(S)}{t'}
 \le \frac{t}{t'}(1/2+23\eta)\frac{A(S)}t
 \le (1+O(t^{-1/24}))\frac{A(S)}t
 \qquad \text{for all }S\subseteq V .
\]
As the number of trees at least halves, the product of these
factors is bounded by an absolute constant. Indeed, summing the
errors in reverse order gives a geometric series.
Once the number of trees is bounded by a constant, we may return
any remaining tree, losing at most this constant compared with
the average. The initial average was dominated by $2x$.
Initially each tree has incidence vector in $F_Q(x)$. If this
holds at the start of a step, then $F_Q(y)\subseteq F_Q(x)$.
By Lemma~\ref{lem:form} this applies to every tree we recombine
after signing. Thus the final tree satisfies \eqref{eq:face}.

There are $O(\log(m+1))$ steps. We detail at the end of the proof
of Lemma~\ref{lem:form} how to implement the stopping rule without
knowing the implicit constants. For real $x$ the existence statement
follows by approximating $x$ by rational points in its face and
taking a subsequence on which the output tree is constant.
\end{proof}

\subsection{Refining the laminar family}\label{sec:split}

We turn to the proof of Lemma~\ref{lem:form}. At each halving step
we construct the decomposition of Section~\ref{sec:product} anew
at $y$. Its coordinates are edge multiplicities divided by $t$,
so this takes polynomial time given just $G$ and the trees.
Each $T_i$ restricts to a tree in every quotient since
$\chi^{T_i}\in F_Q(y)$. Within this step we refine this family,
keeping $t$ and $A$ fixed in all bounds.

\paragraph{Why refine the family?}
Suppose we could construct a form satisfying the two matrix
inequalities of Lemma~\ref{lem:form} for all but $o(t)$ edges
in each quotient. Deleting these exceptional edges would cost us
at most $o(t)$ trees, regardless of how many quotients there are.
For this it is essential to control the number of exceptions in
each quotient separately. Even a very small fraction of all edges
could contain all edges of one quotient.

We will benefit from the freedom to change what constitutes one
quotient. If a large part of a quotient is connected to the rest
through very few edges, we would like to solve a separate spanning
tree problem on this part. There is a similar reason to split
when the connection goes through very few \emph{vertices}. Indeed,
a single vertex of a quotient may correspond to an arbitrarily
large subset of $V$, and a cut in $G$ may split this subset.
We first describe the refinement we can afford. We will only
perform a refinement when one of two specific tests asks for it.
The first test concerns a given cut of $G$. The second concerns
pairs of edges in the same quotient and gives a bound valid for
all cuts. Section~\ref{sec:geometry} shows how to choose the pairs,
and Section~\ref{sec:matrix} uses both tests to construct the form.

For ease of reference we collect our parameters here.
\[
 \tau=\lceil t^{7/8}\rceil,\qquad
 \kappa=\lceil t^{1/3}\rceil,\qquad
 \gamma=\lceil t^{1/12}\rceil,\qquad
 B=\lceil t^{1/4}\rceil .
\]
The parameter $\tau$ controls the loss in the number of trees
due to refinements. The factor $\kappa$ is the saving we obtain
in the two cut estimates below. We will use this saving to
obtain $L\succeq(\gamma/2)P_e$ with at most $2B$ exceptions
in each quotient.

\paragraph{The refinement rule.}
For each quotient maintain a subgraph $H_F$ using only copies
in $A$, of strength at least $q_F$, initially $q_F=t$.
We refer to an edge copy with its original endpoints as a
\emph{record}, and to the vertices of a quotient as \emph{sites}.
A link of $H_F$ represents one record. The sets of records of
the different quotients are disjoint. By Section~\ref{sec:product}
we can restrict $H_F$ to a union of $\lceil q_F\rceil\le t$
forests retaining strength $q_F$. Orienting each forest towards
roots of its components assigns a tail to each link, with at most
$t$ links assigned to each site.

Partition the sites into $U,W,D$ with $1\le s=|U|\le |W|$.
Write $m=|D|$ for the number of omitted sites in this test and
$j$ for the number of links between $U$ and $W$. A refinement
is allowed if
\begin{equation}\label{eq:adaptive-face-split}
 j+t(m-1)_+ < \frac{\tau s}{\lceil s^{1/4}\rceil},
 \qquad a_+=\max\{a,0\}.
\end{equation}
For a nonsingleton set of sites $Y$, we measure density by the
number of links induced by $Y$ divided by $|Y|-1$, even before
we know whether those links connect $Y$. A single omission is
free because then $|U\cup D|-1=s$.
We need only the refinements exhibited by the tests below.

Set $q=q_F$ and assume inductively that $q\ge t/2$. In a packing
of weight $q$, at most $q(|W|+m-1)$ units lie inside $W\cup D$.
Consequently $U\cup D$ spans at least $qs-j$ links. The denominator
$s+m-1$ is positive, since for $s=1,m=0$ the minimum cut has
size at least $q>\tau$ for large $t$. Its density is at least
$q'=q-2\tau/\lceil s^{1/4}\rceil$. Indeed its shortfall from
$q$ is at most $(j+q(m-1))/(s+m-1)$ and $s+m-1\ge s/2$.

Choose an inclusion-minimal nonsingleton set $Y\subseteq U\cup D$
of density at least $q'$. To find it, try excluding one site at a
time and test for the existence of such a subset in what remains.
Maximize $|E_{H_F}(Y)|-q'|Y|$ with each possible pair forced
inside, using the closure calculation of Section~\ref{sec:product}.
For any partition of $Y$ into $k\ge2$ parts, minimality bounds
the internal links of the parts by $q'(|Y|-k)$ in total. Hence
$Y$ has strength at least $q'$. Introduce $Y$ as a new inner
quotient, with its sites understood as subsets of $V$, and
contract it in the old quotient. Projecting and pruning the old
packing preserves strength $q$ in the contraction. Trim the two
graphs by the forest construction above.

The new inner rank is at most $(1+\tau/t)s$ by
\eqref{eq:adaptive-face-split}, while the outer rank is at least
$s$. Thus the inner rank is at most $0.7$ times the former rank
for large $t$. Only inner descents decrease the strength guarantee.
Along a chain the successive inner ranks decrease geometrically,
and $s$ is at least half the new inner rank. Summing the losses
$2\tau/\lceil s^{1/4}\rceil$ backwards therefore gives at most
$2^{5/4}\tau\sum_{i\ge0}0.7^{i/4}\le100\tau$, since the last
inner rank is at least one and $0.7^{1/4}<0.95$.
This proves $q_F\ge t-100\tau$ throughout and closes the induction.
The number of quotients increases at each refinement and is bounded
by $n-1$.

\paragraph{Testing cuts of the original graph.}
On a cut $\delta(S)$ call a member of $\cF$ mixed if it meets
both shores and pure otherwise. In each quotient take the mixed
children as omissions and group the pure children by shore.
Write $m_F,j_F,s_F$ for the counts above, setting $s_F=j_F=0$
if at most one pure shore occurs. We abbreviate them to $m,j,s$
within a quotient. The mixed members form a rooted tree for a
nontrivial cut. At a leaf at least $t/2$ records cross the cut
by the strength bound, and distinct leaves are disjoint. Since
the sum of the outdegrees at branching nodes is at most twice
the number of leaves,
\begin{equation}\label{eq:branch}
     \sum_{F:m_F\ge2}m_F\le4A(S)/t,\qquad
     \sum_F j_F\le A(S).
\end{equation}

Mark any records of the graphs $H_F$ at most twice each,
giving them color $F$. Write $b_F(S)$ for the smaller of the
two counts of marks of color $F$ lying wholly on the two shores,
ignoring records split by the cut. The marks wholly on the shore
with fewer pure sites have tails there or at mixed sites. Thus
$b_F(S)\le2t(s+m)$. When $m=1$ and $s=0$, every link has a pure
end and $b_F(S)=0$. On any queried cut either we find a refinement
or we obtain, for an absolute $C_0$,
\begin{equation}\label{eq:adaptive-ball-certificate}
       \sum_F\sqrt{b_F(S)}\le C_0 A(S)/\kappa.
\end{equation}
Indeed, for $s\ge1$ failure of the refinement test gives
$j+t(m-1)_+\ge\tfrac12\tau\sqrt{s}$, and
$\kappa\sqrt t=O(\tau)$. This also covers the extra unit for
$m=1$. For $m\ge2$ we have $\kappa\sqrt{tm}=O(tm)$, so
\eqref{eq:branch} bounds all remaining terms. This proof applies
to any choice of the marks.

\subsection{Testing pairs of records}\label{sec:matching}

In one quotient $H_F$ take $N\ge1$ demands between records, with
each record occurring at most twice. In polynomial time we
either obtain a refinement or certify, on \emph{every} cut of $G$,
\begin{equation}
 \frac{\kappa}{\lceil\sqrt N\rceil}
 \#\{\text{demands between opposite whole records}\}
 \le j+5tm\,\mathbf1_{\{m\ge2\}}.
 \label{eq:adaptive-matching-certificate}
\end{equation}
Two records are \emph{opposite whole records} if the two original
edges lie entirely on different shores. Use the assigned tails as
terminals. We write $m$ for the number of mixed children as in
the preceding cut test. In addition run a separate
test for each single-site deletion on the remaining graph,
switching any terminal at the deleted site to the other endpoint
of its record. No site has more than $4t$ terminal incidences,
even after switching.

Here the deleted vertex had at most $t$ assigned copies, and
each copy appears at most twice. If all terminal pairs coincide
the corresponding test passes automatically.

On the test graph minimize $J=\sum_e z_e+t\sum_i p_i$
over nonnegative variables and a pseudometric $d'$ subject to
\[
 d'_{ij}\le z_e+(p_i+p_j)/2\quad(e=ij),\qquad
 \sum_{ab\ {\rm demands}}d'_{ab}=1 .
\]
In deletion tests impose $p=0$. Infeasibility means every
demand has coincident terminals. If $J\ge\kappa/\lceil\sqrt N\rceil$,
use coordinates zero and one on pure sites and $1/2$ on omitted
sites, unit $z$ on pure crossings and unit $p$ on omissions.
Rescaling to the normalization pays for all separated pure
terminals. If $m=1$ use the corresponding deletion test, with
no further omissions. If $m\ge2$ the additional cost of
demands meeting omissions is at most
$\kappa\min(N,4tm)/\sqrt N\le2\kappa\sqrt{tm}\le4tm$.
This proves \eqref{eq:adaptive-matching-certificate} if all
tests pass.

\paragraph{Extracting a split.}
Otherwise by sorting the demand distances there are $k$
demands of distance at least $8R$ with $kR\ge1/(8H_N)$,
where $H_N$ is the $N$th harmonic number. Use a uniform radius
in $[R,2R]$ and a uniform order of the distinct terminal sites.
Site $i$ takes the first center $v$ with $d'_{vi}-p_i/2$
at most the radius. Assign it to that center if $d'_{vi}+p_i/2$
is also at most the radius, omitting it otherwise. Put all
untouched sites in one additional cluster.

The expected number of links between pure clusters plus $t$
times the number $m'$ of new omissions is at most $H_{2N}J/R$.
An omission interval has length at most $p_i$. For a link
the interval on which a center covers one end fully and misses
the other has length at most $z_e$ by the link constraint.
Rank the centers by the first lower endpoint touching the site
or either link end. A center of rank $a$ wins with probability
at most $1/a$ on the indicated interval. In this upper bound
count a link even if the missed endpoint is later omitted.
Enumerate the radius intervals determined by the endpoints,
then use conditional expectation for the order. For each term
the first eligible center is either fixed or uniform among
the remaining eligible centers. This gives a deterministic
choice with cost $O(\log^2(2N))\kappa k/\sqrt N$.

All long demands with pure terminals join different clusters,
since each terminal touches at least its own center and a
cluster with a center has diameter at most $4R$. If at least
$k/2$ long demands touch omissions, $k\le\min(N,8tm')$.
For $x\ge1$ we have
\[
 \sup_{N\ge1}\frac{\min(N,x)\log^2(2N)}{\sqrt N}
 \le C_1\sqrt x\log^2(2x)
\]
by grouping $N>x$ dyadically. Hence the cost is $o(tm')$
uniformly for $m'>0$, a contradiction. Otherwise bipartition
the clusters by conditional expectation to separate at least
$k/4$ long demands. For the smaller pure size $s$ we have
$k\le\min(N,16ts)$. Thus
\[
 j+tm'\le O(\kappa\sqrt{ts}\log^2(2ts))
       =o\big(\tau s/\lceil s^{1/4}\rceil\big)
\]
uniformly in $s$, since the ratio is at most a constant times
$t^{-1/24}s^{-1/4}\log^2(2ts)$, which tends to zero uniformly
for $s\ge1$. In a deletion test
$m'=0$ and restore the deleted site as the sole omission.
In a regular test $m=m'$. In either case we have
\eqref{eq:adaptive-face-split}.

\subsection{A packing estimate for marked edges}\label{sec:geometry}

Fix a metric $d$ on the original vertices. Write $d_e=d(u,v)$
for $e=uv$, and $D=\sum_{e\in A}d_e$. Test
\eqref{eq:adaptive-face-split} on every cut given by a closed ball
centered at a vertex. It suffices to sort distances, keeping ties
together. In the absence of a refinement,
\eqref{eq:adaptive-ball-certificate} holds on all these cuts.

Orient each marked record $i$ for the purposes of this estimate,
calling its first endpoint $x_i$ its center. This choice is
independent of the assigned tail in the quotient. Write $e_i$ for
the record. Give it a radius $r_i$ which is a power of two and
assume $d_{e_i}\le4r_i$. Assume also that centers at the same
radius $r$ are at distance greater than $900r$ from one another
across all colors. Put $W=\sum_F\max_{i:\,\text{color }F}r_i$,
using zero for empty maxima.

For a triple of vertex pairs $ab,e,e'$ we use the expression
$P_{ab}-P_e-P_{e'}$. Its value on a metric denotes
$d(a,b)-d_e-d_{e'}$. Write $Z[d]$ for the linear combination
of these values in a specified sum $Z$ of such expressions.

\begin{lemma}\label{lem:marked}
For all sufficiently large $t$ and rational $d$, we can in
deterministic polynomial time either exhibit a test satisfying
\eqref{eq:adaptive-face-split} and carry out the corresponding
refinement, increasing the number of quotients by one, or
construct a sum $Z$ of the above type with
nonnegative coefficients, satisfying
\[
 Z(S)\le21A(S)\quad(S\subseteq V),\qquad Z[d]\ge0,\qquad
 \sum_i r_i=O\left(W+\frac{D+Z[d]}{\kappa}\right).
\]
\end{lemma}
\begin{proof}
We first bound the cost of separating groups of marks, then use
integrals of ball cuts to control the radii inside the groups.

\paragraph{Distances to a majority.}
In each color with $N$ marks take the $\lfloor N/2\rfloor$
largest radii as the top marks and reserve the rest as bottom
marks. The sum of all radii is at most twice the top sum plus
$W$. At a top center $x_i$, let $\rho_i$ be the least radius
containing a strict majority of the bottom centers of its color.
Round $\rho_i$ up to a power of two $R_i$, keeping zero at zero.
Two top centers of the same color with $R_i\le R$ are within
$2R$ of each other by a common bottom center. Discard top marks
with $R_i\le128r_i$. At most one such center per color and radius
exists by separation, so their radii sum to at most $2W$.

Group the remaining top marks by color and common value $R_G=R_i$.
Let $n_G$ be the size of group $G$. In each color $F$ with a
group select one maximizing $\sqrt{n_G}R_G$, and denote this
maximum by $B_F$ (zero if absent). Write $k=n_G$ for the chosen
group size. Inject its members into distinct bottom marks of
the same color. For a uniform injection the expected gain
\[
           d(x_i,x_j)-d_{e_i}-d_{e_j}
\]
for each injected pair $(i,j)$ is at least $3R_G/16$.
Indeed at least half the bottom centers have distance at least
$\rho_i>R_G/2$, and both record lengths are at most
$4r_i<R_G/32$. Try all cyclic shifts of the bottom list against
the ordered group and choose the largest total gain. Each member
sees every bottom mark once, so this attains at least the stated
average.

\paragraph{Using the pair test.}
Test the resulting $k$ demands in this quotient by
Section~\ref{sec:matching}. The two lists are disjoint as lists
of marks, and each record is marked at most twice. In the
absence of a refinement include in $Z$, for each demand,
\[
        \frac{\kappa}{\lceil\sqrt k\rceil}
          (P_{x_i x_j}-P_{e_i}-P_{e_j}).
\]
The parenthesis has positive cut value only for two records
wholly on opposite shores, in which case its value is one.
Summing \eqref{eq:adaptive-matching-certificate} over colors and
using \eqref{eq:branch} gives $Z(S)\le21A(S)$. The gain bound
and $k/\lceil\sqrt k\rceil\ge\sqrt k/2$ imply
\[
        \sum_F B_F\le\frac{32}{3\kappa}Z[d].
\]
For each fixed $p\ge0$ it follows that
\begin{equation}\label{eq:groups}
   \sum_G R_G(1+\log n_G)^p=O_p(Z[d]/\kappa).
\end{equation}
Indeed, within each color the distinct $R_G$ are dyadic,
$R_G\le B_F$ and $\log n_G\le2\log(B_F/R_G)$. Sum the resulting
geometrically decreasing series.

Drop $r_i<R_G/n_G$ at cost
at most $R_G$ per group. Keep the original $n_G$ in these
estimates. Now $l_i=\log_2(R_i/r_i)\le\log_2 n_G$.

\paragraph{Ball counts.}
Realize $d$ by the complete graph with edge lengths given by $d$,
adding a distinct interval of length $d_e$ for every copy $e\in A$.
Use shortest-path distances on this metric graph, which agree with
$d$ on $V$. At a remaining
center $x_i$ write $r=r_i$. For $7r\le a\le8r$ let $m_i(a)$
count remaining top marks wholly in the closed ball of radius $a$
with $r_j\le r$ and $R_j\ge64r$. This includes $i$. In each
represented color choose one counted center. At least half its
bottom centers are at distance greater than $32r$ from it,
with record lengths at most $4r$. These bottom records lie wholly
outside the ball since the chosen center is within $8r$ of $x_i$.
There are at least as many bottom marks as top marks in this color.
Hence its whole-record minority is at least half the counted number
of this color. By \eqref{eq:adaptive-ball-certificate}, the cut of
the ball in $A$ has size at least $\kappa\sqrt{m_i(a)}/(\sqrt2 C_0)$.

\paragraph{Choosing intervals.}
Start $u_i=7r$ and set
\[
 h=\min(l_i,\lfloor\log_2 m_i(u_i)\rfloor),\qquad
 w_h=1/(100(1+h)^2).
\]
If $h<l_i$ and $m_i(u_i+w_h r)\ge2^{h+1}$, advance $u_i$
by $w_h r$ and repeat. Each advance increases $h$ and the
widths sum to less than $r$. Use the closed ball of radius
$a_i=u_i+w_h r/2$ with buffer $\beta r$, $\beta=w_h/4$.
Split by final $h$, by whether $h=l_i$, and by $\log_2 r_i$
modulo $2h+40$. Distinct radii in one class differ by a factor
at least $K=2^{2h+40}>10^6/\beta$.

Within a class consider marks in decreasing radius, rejecting
$j$ if an earlier chosen $i$ satisfies
\[
 d(x_i,x_j)\le a_i+\beta r_i,\qquad R_j\ge64r_i.
\]
Equal radii do not interfere. When $h<l_i$, all such rejected
marks are counted at $u_i+w_h r_i$ since $4r_j\le4r_i/K$.
There are fewer than $2^{h+1}$, of total radius at most $r_i$.
When $h=l_i$ the same holds for $j$, so $R_j=2^h r_j<64r_i$
for smaller radii and no rejection occurs.

\paragraph{Intersections.}
For a chosen $i$ let $E_i$ be the set of distances from $x_i$
of points in its ball also belonging to a smaller chosen ball
of the class. We claim that
\[
 \sum_{i\ {\rm chosen}} |E_i|
 \le8\sum_{G\ {\rm represented}} R_G
\]
within this class, using length on the real line. Assign each group $G$ to a smallest-radius
chosen $i$ with $R_G<64r_i$ and some chosen member center
of $G$ in the buffered ball of $i$, if one exists. All choices
here are within the class. The target is unique at that radius
since two eligible targets would have centers at distance at
most $18r_i+2R_G<146r_i$.

Fix a point $p$ of intersection at $i$ with a smaller chosen
ball $j$. Maintain $r_j<r_i$ and $d(p,x_j)\le140r_j$.
Thus $x_j$ lies in the buffered ball of $i$ and selection gives
$R_{G_j}<64r_i$. The group $G_j$ is eligible for $i$.
If assigned to $i$, then $p$ is within $140r_j+2R_{G_j}
<4R_{G_j}$ of a fixed group center. Otherwise its assigned
target $k$ satisfies $r_j<r_k<r_i$ by uniqueness and
$128r_j<R_{G_j}<64r_k$. Also
\[
 d(p,x_k)\le140r_j+2R_{G_j}+9r_k
 \le(140/K+128+9)r_k<140r_k.
\]
Replace $j$ by $k$. The strictly increasing chain terminates.
Consequently $E_i$ is covered by intervals of length $8R_G$
for the groups assigned to $i$, proving the claim.

\paragraph{Summation.}
Integrate the ball cuts from $u_i$ to $a_i$ outside $E_i$.
The used portions of the intervals for the copies in $A$ are disjoint
among chosen balls of the class by exclusion of smaller balls
and separation at equal radii. On each interval the distance
function is $1$-Lipschitz and covers all values between the
endpoint distances. Thus
\[
 \sum_{i\ {\rm chosen}}2^{h/2}(w_h r_i/2-|E_i|)_+
 \le\sqrt2 C_0 D/\kappa.
\]
Including rejections, the class costs at most
$O((1+h)^2)(2^{-h/2}D/\kappa+\sum_{G\ {\rm represented}}R_G)$.
There are $O(1+h)$ classes at $h$ and a group occurs only for
$h\le\log_2 n_G$. The length terms are summable and the other
terms cost $O(\sum_G R_G(1+\log n_G)^4)$. By \eqref{eq:groups} with $p=4$ this proves the claimed estimate,
including the discarded marks. Only the grouping, the injections
and the tests are needed to construct $Z$. The metric graph and
the integration over radii enter solely in the proof.
\end{proof}

\subsection{Constructing the auxiliary quadratic form}\label{sec:matrix}

\begin{proof}[Proof of Lemma~\ref{lem:form}]
We construct $L$ by averaging symmetric matrices that satisfy
the cut bound. To ensure that the average dominates the required
edge matrices, we test each candidate against a block diagonal
positive semidefinite matrix of trace one. There is a block for
positivity of $L$ and one for each record still under consideration.
We allow a separate budget of exceptions in each quotient.
A refinement at any point restarts this construction with the new
quotients, keeping the original $A$ and $t$ of this step.

\paragraph{Matrix responses.}
Given positive semidefinite blocks $X_0$ and $X_e$ for
$e\in\bigcup_F H_F$ of total trace one, set
\[
 Y=X_0+\sum_e X_e,\quad d_0(x,y)=\langle Y,P_{xy}\rangle,
 \quad D_0=\langle Y,P_A\rangle,\quad
 w_e=\gamma\langle X_e,P_e\rangle .
\]
Here $\langle\cdot,\cdot\rangle$ is the trace inner product.
Writing each potential as a sum of differences on its path to
$v_0$ in one tree and applying Cauchy--Schwarz yields
$P_A\succeq I/n^2$, hence $D_0\ge1/n^2$.
Write $P=\sum w_e\le2\gamma |A|$ and
$H_*=\sum_F\max_{e\in H_F}w_e$. Put a deficit $p_e=B$ at
one maximum in each quotient and zero elsewhere. We seek a
symmetric matrix $L$ of cut cost at most $22A$ such that the
block diagonal response
\[
 M=\operatorname{diag}\big(L,(L-\gamma(1-p_e)P_e)_e\big)
\]
has inner product at least $\mu=1/(10n^2)$ with the given
blocks, equivalently
$\langle Y,L\rangle-P+BH_*\ge\mu$. An individual response
may be indefinite.

Set $\epsilon=1/(100n^2|A|)$. If
$d_0(x,y)-d_0(x,z)-d_0(z,y)>\epsilon$, take
\[
 L=(2\gamma |A|+1)(P_{xy}-P_{xz}-P_{zy})/\epsilon .
\]
This has nonpositive cut values and achieves the required
payoff. Otherwise adding $\epsilon$ to $d_0$ off the diagonal
gives a metric $d$ with $D=\sum_{e\in A}d_e\le1.01D_0$.
Test \eqref{eq:adaptive-face-split} on the cuts of $G$ induced by
all balls centered at vertices, by sorting distances including
ties. Unless a split occurs, \eqref{eq:adaptive-ball-certificate}
holds on every ball cut used below.

\paragraph{Reducing prices to separated centers.}
For $w_e>0$ use the function of vertex values
$f_e=X_e b_e/\sqrt{\langle X_e,P_e\rangle}$, zero at $v_0$.
Then $\sum f_e f_e^\top\preceq Y$ by Cauchy--Schwarz. Thus the
vector of values satisfies $\|f(x)-f(y)\|^2\le d(x,y)$ and
the drop on record $e$ in its own coordinate has square
$w_e/\gamma$. These functions are only used in the proof.
The records of $d_e\ge2w_e$ cost at most $D/2$ in price.

For the remaining records at dyadic $r\le w_e<2r$ put
$u=\gamma$ and $a=1/(64u)$. Take a maximal set of their
endpoints separated by more than $ar$.
Each endpoint vector is within $\sqrt{ar}$ of a center
vector. The two corresponding centers for a record have
vector distance at most $(9/4)\sqrt r$ since $d_e<4r$.
In coordinate $e$ their difference in absolute value is at least
$\sqrt{r/u}-2\sqrt{ar}=(3/4)\sqrt{r/u}$.
The coordinate unit vector therefore has projection of norm
at least $1/(3\sqrt u)$ on the span of the center vectors.
Summing the squared projections bounds the number of records
by $10u$ times the number of centers.

At a fixed radius repeatedly remove clusters of at least
$10^7/a$ centers in a vertex-centered ball of radius $1000r$.
The radius sum of removed centers over all scales is
$O(a^{-1}\log(2/a))D/t$. To prove this, take a shortest tree
among the $t$ given trees and double its edges, obtaining
a tour of length at most $2D/t$. View the tour as a continuous
walk in the metric graph of Section~\ref{sec:geometry}, including
the interiors of the edge intervals. Use $O(\log(2/a))$ residue
classes of scales so that smaller radii in a class have ratio
at most $a/10^7$. Work from small to large in one class.
For each cluster take the union of the closed $ar/10$ balls
of its centers, then include every maximal set built at a smaller radius
that meets this union. The resulting set has diameter at
most $2002r$ by induction. Each included child can meet only
one of the small balls at this scale by separation and its
diameter bound. In fact every smaller child has diameter at most
$2002ar/10^7$, and the small balls about different centers
have separation at least $4ar/5$. Thus sets at the new scale
are disjoint and the entire family is laminar.

Each center is an endpoint of a record with $w_e\ge r$ and
$d_e\ge w_e/\gamma$ by its own coordinate, so the tour reaches distance $ar/10$ from the
center. Follow it from the center until first reaching this
distance. For a cluster of $k$ centers the resulting paths
in the disjoint small balls project by distance from their
centers onto intervals of total length $kar/10$. A child
contributes at most its diameter, since it meets just one
of these balls. The rest is covered by tour length in the
set outside its children. Hence the sum of child diameters
and this remaining length pays both the set diameter and
$kar/20$. Telescoping proves the claimed estimate.

Partition the remaining centers greedily into $O(u)$ classes
so that centers at the same radius in any class are separated
by more than $900r$. Indeed the remaining number in each
$1000r$ ball is less than $10^7/a$. Represent each center by
such an incident record at this scale with that endpoint first, using
its quotient as color. Each record occurs at most twice, and
has length at most $4r$.

Apply Lemma~\ref{lem:marked} to each of these classes. If it
returns a refinement, restart as above. Otherwise in each class
$W\le H_*$ because the radius of a mark is at most the price
of its record. Also $\ip{Y}{Z}\ge Z[d]$, since replacing $d$
by $d_0$ subtracts $\epsilon$ on both negative record terms
and at most $\epsilon$ on the positive term. Let $Z_*$ maximize
$\ip{Y}{Z}$ among the returned sums and zero. Multiplying the
radius estimates for the removed and remaining centers by
$20u$ accounts for all remaining prices, by the bound on the
number of records per scale. Thus
\begin{align*}
 P\ \le\ &D/2
  +O\left(\gamma^2\left(\frac{\log(2\gamma)}{t}
                              +\frac1\kappa\right)\right)D\\
 &+O(\gamma^2/\kappa)\ip{Y}{Z_*}+O(\gamma^2)H_* .
\end{align*}
As $\gamma^2/\kappa=o(1)$ and $\gamma^2=o(B)$, we can take
$L=P_A+Z_*$. Indeed, for all sufficiently large $t$ the terms
in $D$ sum to at most $3D_0/4$, the coefficient of
$\ip{Y}{Z_*}$ is at most one and that of $H_*$ at most $B$.
This gives payoff at least $D_0/4\ge\mu$, while Lemma~\ref{lem:marked}
gives $L(S)\le22A(S)$.

\paragraph{Averaging the responses.}
Let $d_*$ be the sum of the block dimensions and put
$R=(100(1+n+|A|))^{12}$. The displayed formulas bound the operator
norm of every response $M$ by $R$. Indeed $\|P_{xy}\|\le2$,
each sum has at most $2|A|$ terms of coefficients at most
$\kappa$, and the separate triangle response has norm at most
$6(2\gamma|A|+1)/\epsilon$. Set
\[
  \rho=\mu/R,\qquad \eta=\rho/4,\qquad
  T=\lceil16d_*/\rho^2\rceil,\qquad G_j=M_j/R .
\]
In round $j$ use $H_j=-\eta\sum_{i<j}G_i$. The ideal test matrix
is $Q_j=\exp(H_j)/\tr\exp(H_j)$. For a rational implementation
use instead the trace normalization of
\[
  \sum_{\ell=0}^a\frac{(H_j+\eta T I)^\ell}{\ell!},
  \qquad a+1\ge\max\{12\eta T,\lceil\log_2(32/\rho)\rceil\},
\]
choosing the least sufficient nonnegative integer $a$. The
argument has spectrum in $[0,2\eta T]$. Taylor's remainder gives
relative error at most $(2\mathrm e\eta T/(a+1))^{a+1}\le\rho/32$
on each eigenvalue. Normalization removes the scalar exponential
shift, and the resulting rational positive semidefinite block
matrix is within $\rho/16$ of $Q_j$ in trace norm. Thus the
response to it satisfies $\ip{Q_j}{G_j}\ge15\rho/16$.

For $g(s)=\log\tr\exp(H_j-sG_j)$ one has
$g'(0)=-\ip{Q_j}{G_j}$ and $g''(s)\le1$. To see the latter,
write $K=H_j-sG_j$. The second derivative of the trace before
taking the logarithm is
\[
   \int_0^1\tr\big(e^{(1-v)K}G_j e^{vK}G_j\big)\,dv ,
\]
by differentiating the power series and using cyclicity of trace.
In an eigenbasis of $K$, convexity gives
$e^{(1-v)\lambda_i+v\lambda_k}\le
 (1-v)e^{\lambda_i}+v e^{\lambda_k}$.
Summing against $|(G_j)_{ik}|^2$ bounds the integral by
$\tr(e^K G_j^2)\le\tr e^K$. This proves the derivative bound.
Telescoping $g(\eta)-g(0)$ over rounds gives
\[
 -\eta\lambda_{\min}\Big(\sum_{j=1}^T G_j\Big)
 \le \log\tr\exp(H_{T+1})
 \le \log d_* -15\eta\rho T/16+\eta^2 T/2 .
\]
Consequently the average response has least eigenvalue at least
$\mu(15/16-1/8-1/4)>\mu/2$.

Let $\bar L$ and $\bar p_e$ be the averages of the forms and the
deficits. The blocks show that $\bar L\succeq0$ and
$\bar L\succeq\gamma(1-\bar p_e)P_e$ for every record.
In each quotient the deficits sum to $B$, so fewer than $2B$
records have $\bar p_e>1/2$. Delete these records, leaving $A_0$.
Each nontrivial partition loses at most $2B$ crossing records.
Hence we can pack $b=\min_F\lfloor q_F\rfloor-2B$ trees in each
quotient of $A_0$. We have $b\le t$ and
$b\ge t-100\tau-1-2B\ge t-205t^{7/8}$. Retain their union $A_1$
and combine the trees by index. Each split preserves compatibility
with the preceding quotients, so every choice of local trees on
$A_1$ still gives a tree in the face of $y$. The average form
satisfies $\bar L(S)\le22A(S)$ on every original cut and
$\bar L\succeq(\gamma/2)P_e$ on $A_0$, hence also on $A_1$.

\paragraph{Implementation and stopping.}
Every refinement increases the number of quotients. Within a
fixed decomposition there are polynomially many rounds, tests
and rational linear programs. All rates $q_F$ have polynomial
bit length by the explicit decrements. The entries of every
response are drawn from sums of polynomially many terms determined
by indices, integer parameters and sizes of matchings. Their bit
length is polynomial independently of the bit lengths of the test
matrices. A common denominator for the polynomially many responses
still has polynomial bit length. Matrix powers of polynomial degree
over this denominator, factorials and trace normalization preserve
polynomial bit length. The distances, prices and powers of two used
for grouping are therefore computable with polynomially many bits.
Compare $n_G R_G^2$ to select groups. The functions $f_e$ and the
continuous metric graph are only used in the analysis.

To dispense with knowledge of the cutoff on $t$, retain the
starting trees of each step until the step succeeds. If a proposed
refinement fails the stated rank or strength tests, a required
refinement cannot be extracted from a failed test, the rational
payoff is too small, or $b<t/2$, return any starting tree of
this step. Likewise stop if the positive side of the signing
does not furnish at least $t/4$ trees per quotient, or if
$t\le1$. No such stop is possible for sufficiently large $t$,
by the estimates above. For smaller $t$ a tree of the current
packing costs at most $t$ times the current average on each cut,
even if some additional steps are taken, since their trees use
only copies from this packing. Thus the stopping rule changes
only the absolute constant in Theorem~\ref{thm:face}.
\end{proof}

\section{Deterministic prize preservation for thin independent sets}\label{sec:prize}

To prove Theorem~\ref{thm:prize} we repeatedly halve integer
multiplicities. We round one or two odd entries per move,
preserving fractional independence. At the end of each step we
may delete some rounded-up copies to satisfy the cut bounds.
We choose the rounding directions to limit the prize lost.

We use a variant of pipage rounding~\cite{AS}. Following Harvey
and Olver~\cite{HO} and the laminar case of Blauth and
Zenklusen~\cite[Section~4.1]{BZ}, we guide the rounding by a
pessimistic estimator. For each move, the average of the two
child estimates must be at most the current estimate of prize loss.

\subsection{Ordered pairs and the deterministic halving step}

Each symbol $e\in E$ occurs twice in a list, at positions $a_e,b_e$.
For a binary string $s$ on the positions let
$D(s)=\{e:s_{a_e}\ne s_{b_e}\}$ and let $k(s)$ count changes
between consecutive bits. We prove the prize guarantee of
Theorem~\ref{thm:prize} with the ordered bound
\begin{equation}\label{eq:ordered}
       |I\cap D(s)|\le O(\eta^{-20})\big(x(D(s))+k(s)\big)
                        \qquad\text{for all }s.
\end{equation}
For this bound the only hypothesis on $x$ is $x\in P(\cM)$.
For the graph, we first construct a globally thin spanning tree.
We may assume $|V|\ge2$, since otherwise there are no nontrivial
cuts. Let $B$ be the absolute constant of
OpenAI~\cite[Corollary~7.1]{OpenAI} and set $C_{\rm o}=48B$.
Choose a rational vector $x'$ with $x\le x'\le 2x$,
taking $x'=x$ for rational $x$. Then $x'(\delta(S))\ge1$ for all
$\varnothing\ne S\subsetneq V$. Hence \cite[Corollary~7.1]{OpenAI}
with zero costs computes, deterministically in polynomial time, a
spanning tree $T$ with
\[
 |T\cap\delta(S)|\le 24B\,x'(\delta(S))\le C_{\rm o}x(\delta(S))
 \qquad(\varnothing\ne S\subsetneq V).
\]
Order the edge endpoints by the first visit to their vertex in
a depth-first traversal of $T$. Break ties arbitrarily. A cut gives a
string with $D(s)=\delta(S)$ and $k(s)\le2C_{\rm o}x(\delta(S))$,
since each tree edge is traversed twice and passing to a subsequence
cannot increase the number of changes. Thus \eqref{eq:ordered}
gives the theorem, absorbing $1+2C_{\rm o}$ into the
absolute constant.

\paragraph{Sign choices.}
On a list with $m=|E|\ge1$ symbols with positive prizes let
$0<\eps\le1/16$ and $\rho=1/2+\eps$. A move specifies either a
free symbol or two distinct free symbols. For a single symbol
we may choose either sign. For a pair the choices are $(+,-)$
and $(-,+)$. The moves may depend on all previous choices.
They continue until no symbol is free. Denote the positive
symbols by $R$.

\begin{lemma}[Deterministic halving]\label{lem:half}
There is an absolute integer $\Lambda_0\ge1$ with the following
property. For every positive integer $\Lambda$ put
$C=\Lambda\eps^{-20}$. For real prizes and $\eps$ as above,
we can choose the signs and a set $J\subseteq R$ satisfying
\begin{align}
 p(J)&\ge (1/2-\eps)p(E)\quad\text{if }\Lambda\ge\Lambda_0,\label{eq:halfprize}\\
 |J\cap D(s)|&\le
     \frac{\rho |D(s)|+C k(s)}{1-\eps}\quad\text{for every }s.
                                                \label{eq:halfcut}
\end{align}
For rational data a deterministic algorithm gives these guarantees
with the same $\Lambda_0$. With moves supplied one at a time, its
total running time is polynomial in the input length,
$\log(1+\Lambda)$ and $1/\eps$.
\end{lemma}

Section~\ref{sec:assembly} shows how to specify moves that
preserve matroid feasibility under either choice of signs.
To choose between them we bound the cost of the deletions
needed to enforce the cut inequalities. For a complete assignment
we obtain this bound from a semidefinite program. For a partial
assignment we construct a convex relaxation whose value dominates
the average of the two values after the next move. We first
prove this averaging property, then bound the initial value in
Section~\ref{sec:free} and give the algorithm for choosing signs
in Section~\ref{sec:choices}.

\subsubsection{The deletion problem at a complete assignment}\label{sec:deletion}

Normalize the prizes of this step to $p(E)=1$.
Use $m$ for the number of symbols and $n=2m$ for the number of
positions in this step.
Ground the last position, writing $u_i$ for the coordinate
vectors in dimension $n-1$ and $u_n=0$. Define
\[
 P_{ij}=(u_i-u_j)(u_i-u_j)^\top,\quad
 P_e=P_{a_e b_e},\quad
 T_{ijk}=P_{ij}+P_{jk}-P_{ik}.
\]
Use all ordered triples of distinct positions. Write
$L=\sum_{i<n}P_{i,i+1}$.
For the set $R$ of positive signs solve
\begin{equation}\label{eq:sdp}
\begin{aligned}
 \min\quad &\sum_{e\in R}p_e y_e\\
 \text{s.t.}\quad&
 B=\rho\sum_{e\in E}P_e+C L-\sum_{e\in R}(1-y_e)P_e
                 -\sum_{ijk}\alpha_{ijk}T_{ijk}\succeq0,\\
 &0\le y_e\le1\ (e\in R),\qquad \alpha_{ijk}\ge0 .
\end{aligned}
\end{equation}
Every feasible point satisfies
\[
 \sum_{e\in R\cap D(s)}(1-y_e)\le\rho |D(s)|+C k(s).
\]
Indeed, evaluate on the bits after subtracting the grounded bit.
A squared difference of bits equals their disagreement indicator, and each triangle
term is nonnegative.

\paragraph{Dual.}
For $X\succeq0$ write $M_{ij}=\ip{P_{ij}}{X}$ using the trace
inner product and $M_e=M_{a_e b_e}$. These are squared Euclidean
distances, allowing coincidences. Impose all triangle inequalities
$M_{ik}\le M_{ij}+M_{jk}$. Write
$\ell(M)=\sum_{i<n}M_{i,i+1}$. The optimum in \eqref{eq:sdp} is
\begin{equation}\label{eq:dual}
 \max_M\left\{\sum_{e\in R}\min(p_e,M_e)
              -\rho\sum_{e\in E}M_e-C\ell(M)\right\}.
\end{equation}
Indeed, subtract $\ip{B}{X}$ from the objective. Minimizing
over the nonnegative $\alpha$ enforces the triangles, and each
box for $y_e$ gives the stated minimum. Strict feasibility,
verified next, gives equality and dual attainment by Slater's
condition.

\paragraph{Bit complexity.}
Use a block diagonal matrix with blocks $B$, the scalars $y_e$,
$1-y_e$, and $\alpha_{ijk}$, with affine equalities specifying
all relations and zero off-block entries. These equalities have
rational coefficients for rational data. At $y_e=3/4$
and $\alpha_{ijk}=1/(100n^6)$ this matrix is positive definite.
Indeed $L\succeq I/n^2$ by writing the coordinates as sums of
path differences from the ground and using Cauchy--Schwarz.
The net coefficients of the symbol matrices are nonnegative,
and the norm of the subtracted triangle sum is at most
$6n^3/(100n^6)$. In particular the relative Frobenius ball of
radius $1/(200n^6)$ about this point in the affine space is feasible.

Pair $B$ with $I+\mathbf1\mathbf1^\top$. All distinct distances
and all triangle slacks for this test matrix are two. Thus
$\sum\alpha_{ijk}\le \rho m+C(n-1)$ and
$\tr B\le2(\rho m+C(n-1))$ throughout the feasible set.
A ball about the indicated center of radius $20(C+1)n^3$
therefore contains the set. For rational data the polynomial-time SDP theorem
of Gr\"otschel, Lov\'asz and Schrijver~\cite{GLS81}, in the form
stated by de Klerk and Vallentin~\cite[Theorem~1.1]{dKV}, gives a rational \emph{feasible} point
within any positive rational additive tolerance in time polynomial
also in the bit length of the tolerance. Every optimal $M$ in
\eqref{eq:dual} has $\ell(M)\le1/C$ since zero is dual feasible,
the positive term is at most one and the other charges are
nonnegative. In particular all its entries are at most one by
the path triangle inequality.

\subsubsection{A convex bound for partial assignments}\label{sec:summary}

Let $\sigma$ be the current partial assignment and let $U$ be
its set of free symbols. Define $V(\sigma)$ as the maximum of
\begin{equation}\label{eq:V}
        \sum_e s_e-\rho\sum_e N_e-C\ell(N)
\end{equation}
over the following convex constraints. The variables $s_e$ in
this objective represent contributions of successful symbols,
independently of the binary strings in the cut bound. A semimetric
here is symmetric and nonnegative, with zero diagonal and the
triangle inequalities. Write $N_e=N_{a_e b_e}$, and similarly
for other matrices. Require $N$ to be a semimetric with entries
at most two and
\[
                       0\le s_e\le\min(p_e,N_e).
\]
The rest of the constraints have two purposes. The first group
will exclude short detours in an auxiliary graph. The second
will bound the number of its edges between small clusters.

\paragraph{Tangent inequalities.}
Set $A=4/\eps^2$, $\kappa=\eps^2/A$ and $\delta=\kappa/1000$.
For each $e$ make a geometric grid starting at $p_e/A$ and
multiplying by $1+\delta$ until first reaching or exceeding
$2p_e$. For each index $a=(e,q_a)$ of this grid introduce
scalars $u_a,c_a$, a matrix $D^a$ and scalars $r_{af}$ for all
symbols $f$. Use the abbreviation $\Psi_a=q_a c_a+D^a_e$.
Impose
\begin{align}
 &D^a,\ N-D^a\text{ are semimetrics},\qquad
   0\le u_a\le A,\quad 0\le c_a\le A,\quad
   q_a c_a\le N_e/2,\quad \Psi_a\le N_e, \label{eq:semis}\\
 &r_{af}=\sigma_f u_a\quad(f\notin U),\qquad
   q_a r_{ae}\ge 2s_e-N_e,\qquad
   u_a^2+\tfrac12\sum_{f\in U}r_{af}^2\le 2A c_a .
                                                      \label{eq:bessel}
\end{align}
For all $a=(e,q_a)$, $b=(g,q_b)$ with $e\ne g$, and all $f$,
require
\begin{equation}\label{eq:tangent}
          q_b c_a+D^a_g-\Psi_b
                 \ge\frac{q_b}{2A}(r_{af}-r_{bf})^2 .
\end{equation}

\paragraph{Logarithmic determinants.}
Use every dyadic bin $[l,2l)$ meeting
$[\min_e p_e/(2A),2]$, where $l$ is a power of two.
Set $t=\eps/(4Al)$ in this bin. Each bin has its own variables
$K,z$, with $K$ a positive semidefinite matrix on the positions
with diagonal one. Require
\begin{align}
 1-K_{ij}&\le tN_{ij}\quad(i\ne j),&
 z_e&=\sigma_e(1-K_e)\quad(e\notin U),\label{eq:kernel}\\
 z_e&\ge t\big((2-\eps/2)s_e-N_e\big)\quad(tp_e\le\eps).
                                                     \label{eq:score}
\end{align}
For every subset $F$ of symbols let $V_F$ consist of its $2|F|$
endpoint positions, and let $K_F=K[V_F,V_F]$. Require
\begin{equation}\label{eq:entropy}
             \sum_{e\in F\cap U}z_e^2\le16\log\det(I+K_F)
                            \qquad(F\subseteq E).
\end{equation}
All logarithms without a subscript are natural. The left side is
convex and the right side concave. In particular no product of
unknown signs and unknown matrix entries occurs in the program.

\begin{lemma}\label{lem:midpoint}
For a complete assignment $V(\sigma)$ bounds the optimum of
\eqref{eq:sdp} from above. For any allowed move with two children
$\sigma^+,\sigma^-$ one has
\[
        V(\sigma)\ge\tfrac12(V(\sigma^+)+V(\sigma^-)).
\]
\end{lemma}
\begin{proof}
At a complete assignment take an optimal dual $M$ in
\eqref{eq:dual}, $N=M$ and
$s_e=\ind_{\{e\in R\}}\min(p_e,M_e)$. Put
\[
 h(v)=\min(v,A),\qquad
 \phi(v)=
 \begin{cases}v-v^2/(2A)&0\le v\le A,\\ A/2&v\ge A.\end{cases}
\]
With $v=M_e/q_a$ take $u_a=h(v)$, $c_a=u_a^2/(2A)$,
$D^a=\phi'(v)M$ and $r_{af}=\sigma_f u_a$.
Then $\Psi_a=q_a\phi(v)$ and \eqref{eq:semis} holds. For a
positive sign $q_a u_a\ge\min(p_e,M_e)$ since $Aq_a\ge p_e$.
For a negative sign use $q_a u_a\le M_e$.
This proves \eqref{eq:bessel}. For any $v,w\ge0$,
\[
 \frac{h(v)^2}{2A}+\phi'(v)w-\phi(w)
                    \ge\frac{(h(v)-h(w))^2}{2A}.
\]
For $w\le A$ this is equality by expansion. Beyond $A$ the
right side is constant and the left side is nondecreasing.
Taking $w=M_g/q_b$ proves \eqref{eq:tangent}.

At each bin take $K_{ij}=\exp(-tM_{ij})$. This is a correlation
matrix. Indeed if $M_{ij}=\|v_i-v_j\|^2$, it is the expected
Gram matrix of the planar unit vectors at angles
$\sqrt{2t}\ip{\xi}{v_i}$ for a standard Gaussian vector $\xi$.
This identity follows from the normal characteristic function
and is used only to prove feasibility. Set $z_e=\sigma_e(1-K_e)$.
Then \eqref{eq:kernel} holds. For $tp_e\le\eps$ on a success,
\[
  1-\exp(-tM_e)\ge t(1-\eps/2)\min(p_e,M_e)
               \ge t\big((2-\eps/2)s_e-M_e\big).
\]
On a failure use $1-\exp(-tM_e)\le tM_e$.
This proves \eqref{eq:score}, and \eqref{eq:entropy} has zero
left side. Thus \eqref{eq:V} attains at least the dual optimum.

Now average any two child solutions coordinatewise. Common
convex constraints remain satisfied. The at most two newly free
$r_{af}$ for a given $a$ are each, up to sign,
$(u_a^+-u_a^-)/2$. The sum of half their squares is at most
the gap between the mean of the child squares of $u_a$ and
the square of the mean. This proves \eqref{eq:bessel}.

For \eqref{eq:entropy} we use that the concavity gap of the
logarithmic determinant controls the change in each matrix entry
(see also Christiano~\cite[Lemmas~7 and~8]{Christiano}).
Fix a bin and $F$ and put
\[
 H=I+(K_F^++K_F^-)/2,\qquad
 \Delta=(K_F^+-K_F^-)/2,\qquad W=H^{-1/2}\Delta H^{-1/2}.
\]
The matrices $I\pm W$ are positive definite. Hence
\begin{align*}
 \log\det H-\tfrac12\log\det(H+\Delta)
            -\tfrac12\log\det(H-\Delta)
  &=-\tfrac12\log\det(I-W^2)\\
  &\ge\tfrac12\|W\|_{\rm F}^2\ge\Delta_{ij}^2/8
\end{align*}
for each entry, since $H_{ii}=2$ gives
$|\Delta_{ij}|\le2\|W\|_{\rm F}$. Each newly free $z_e$ in $F$
is, up to sign, the corresponding entry of $\Delta$. The factor
16 in \eqref{eq:entropy} thus covers both new squares. The old
ones obey Jensen's inequality. This proves feasibility at the
parent, and the objective is linear. The feasible sets are
compact by the displayed bounds, so taking maxima proves the claim.
\end{proof}

\subsection{The value before any sign is fixed}\label{sec:free}

\begin{lemma}\label{lem:root}
For a sufficiently large absolute integer $\Lambda_0\ge1$ and
every integer $\Lambda\ge\Lambda_0$ we have $V(\varnothing)\le\eps^2/4$,
where $\varnothing$ denotes the empty assignment.
\end{lemma}

We prove this directly for arbitrary feasible variables. They
need not be moments of any distribution. Write
$g_e=s_e-\rho N_e$ and call $e$ useful when $g_e>0$ and
$p_e\le A N_e$. The positive contributions of the other symbols
sum to at most $1/A$ because $g_e\le N_e$. For useful $e$,
$p_e/A\le N_e<2p_e$. Choose the least grid point $q_e\ge N_e$,
so $q_e\le(1+\delta)N_e$. In this section use subscript $e$ in
place of $(e,q_e)$ for the corresponding variables. By
\eqref{eq:semis} and \eqref{eq:bessel}, with all signs free,
\begin{equation}\label{eq:rootbias}
  r_{ee}\ge\eps,\qquad
  \sum_f r_{ef}^2\le4A c_e,\qquad
  \kappa/4\le c_e\le1/2 .
\end{equation}
Put an arc $e\to f$ between distinct useful symbols when
$r_{ef}\ge\eps/2$. Each outdegree is at most $8A/\eps^2$.
Every induced undirected subgraph therefore has a vertex of
degree at most $16A/\eps^2$. Greedy coloring in reverse order
of removal and retaining a heaviest class $J_0$ gives
\begin{equation}\label{eq:color}
 \sum_{e\ {\rm useful}}N_e\le(1+16A/\eps^2)\sum_{e\in J_0}N_e .
\end{equation}

\subsubsection{Indispensable edges}
Let $H$ be the consecutive path on the positions, with edge
lengths given by $N$, together with a separate chord for every
$e\in J_0$ of length $w_e=N_e-\Psi_e/2$. Since
$N_e/2\le w_e\le N_e$, we have $N_{ij}\le2\operatorname{dist}_H(i,j)$.

\begin{lemma}\label{lem:essential}
Every walk in $H-e$ joining the endpoints of a chord $e$ has
length at least $(1+\kappa/20)w_e$.
\end{lemma}
\begin{proof}
For another chord $g$, use $f=g$ in \eqref{eq:tangent}.
By the absence of an arc $e\to g$ and \eqref{eq:rootbias},
\[
 N_g c_e+D^e_g-\Psi_g
 \ge q_g\kappa/8-(q_g-N_g)c_e
 \ge \kappa N_g/10 .
\]
For a consecutive path edge $g$ use $N_gc_e+D^e_g\ge\kappa N_g/4$,
with no $\Psi_g$ term. Consider an alternative walk $P$, counting
each traversal separately, and
write $S=\sum_{g\in P}N_g\ge N_e$. Summing the bounds gives
\begin{align*}
 \sum_{g\in P\cap J_0}\Psi_g-\Psi_e
 &\le (S-q_e)c_e+\sum_{g\in P}D^e_g-D^e_e-\kappa S/10\\
 &\le \tfrac32(S-N_e)-\kappa S/10 .
\end{align*}
The second inequality uses that $N-D^e$ is a semimetric,
$q_e\ge N_e$ and $c_e\le1/2$. The excess length over $w_e$
is at least $(S-N_e)/4+\kappa S/20$, as required.
\end{proof}

\subsubsection{How the determinant bounds local density}

\begin{lemma}\label{lem:clusters}
Put $\beta_0=\eps^3/(2048A)$. Let $F$ be a set of chords with
lengths in a dyadic bin $[l,2l)$. Suppose there are $r\ge1$
representatives in $H$ such that each endpoint of each chord in
$F$ is within distance $\beta_0 l$ of some representative.
Then $|F|\le245760\,\eps^{-8}\log(2/\eps)\,r$.
\end{lemma}
\begin{proof}
The case $F=\varnothing$ is immediate. Otherwise put $m'=|F|$.
The bin occurs in the program since $p_e/(2A)\le w_e\le2$
for $e\in F$. For each such $e$ we have
$l\le N_e<4l$ and $tp_e\le\eps$. Thus \eqref{eq:score} gives
\[
   z_e\ge t\big(2s_e-N_e-\eps s_e/2\big)
       \ge \tfrac32\eps tN_e\ge\theta,\qquad
   \theta=\eps t l=\eps^2/(4A).
\]
Take unit Gram vectors for the correlation matrix $K$. Assign each
endpoint to a representative within distance $\beta_0 l$.
By \eqref{eq:kernel} and $N_{ij}\le2\operatorname{dist}_H(i,j)$,
each endpoint vector has squared distance at most $4t\beta_0 l$
from its representative vector. Project the endpoint vectors
onto the span of the representatives. Then $K_F=B+R$ where
$B,R\succeq0$, $\operatorname{rank} B\le r$, $\tr B\le2m'$
and $\tr R\le8m't\beta_0 l$. Concavity of the logarithmic
determinant gives
\[
 \log\det(I+K_F)
 \le \log\det(I+B)+\tr((I+B)^{-1}R)
 \le r\log(1+2m'/r)+8m't\beta_0 l .
\]
Apply \eqref{eq:entropy} to $F$ itself. This is the reason
for imposing the inequality on every subset. We obtain
\[
   m'\theta^2\le16r\log(1+2m'/r)+128m't\beta_0 l .
\]
Since $128t\beta_0 l\le\theta^2/2$, the ratio $x=m'/r$ satisfies
$x\le b\log(1+2x)$ with $b=32/\theta^2$. The inequality
$1+2x\le 2b(1+x/b)\le4b\exp(x/(2b))$ gives
$x\le2b\log(4b)$. Since $b=8192\,\eps^{-8}$ and
$\log(4b)\le15\log(2/\eps)$, this proves the bound.
\end{proof}

\subsubsection{Summing over scales}

\begin{proof}[Proof of Lemma~\ref{lem:root}]
We use the sparse spanner oracle of Le and Solomon
\cite[Definition~1.9 and Theorem~1.10(2)]{LS}. If $J_0$ is empty
there is nothing to bound. Otherwise contract the zero-length
links of the path. No chord collapses, and no two chords become
parallel, since an alternative path would lift at unchanged
length and contradict Lemma~\ref{lem:essential} for the longer
chord. Choose $\xi$ smaller than a quarter of the smallest
remaining length. Subdivide each path link of length $w$ into
$\lceil w/(2\xi)\rceil$ equal segments, all of length in
$[\xi,2\xi]$. The resulting graph is simple and connected with
a spanning path of weight $\ell(N)$. The subdivision is used
only for existence. The algorithm never constructs it.

Use the framework with accuracy $\zeta=c_0\beta_0$ and stretch
parameter $1+\zeta$, where $c_0>0$ is a sufficiently small
absolute constant. At scale $L$ the framework presents disjoint
clusters of diameter at most $\beta\zeta L$ in a subgraph,
hence also in the full graph, for the absolute constant values
of $\beta$ used in the framework. Source edges have lengths in
$[L,2L)$. Take $\beta\zeta\le\beta_0/2$ and $\beta\zeta<1/2$.

Return all distinct source edges. If there are $r$ clusters,
the number of source chords is $O(\eps^{-8}\log(2/\eps))r$ by
Lemma~\ref{lem:clusters}, since at most two dyadic bins meet the
scale, each with $l\ge L/2$. In each cluster meeting a source
chord, choose one such endpoint as representative and lift the
contracted positions to apply the lemma.
Distances between old vertices are unchanged. If the scale
contains a path segment then $L\le2\xi$, so each cluster has
diameter less than $\xi$ and is a singleton. There are at most
$r$ distinct source path segments. This is a polynomial-time
oracle in the graph supplied to it, with stretch one and weight
at most $\chi rL$, where $\chi=O(\eps^{-8}\log(2/\eps))$.

The cited theorem gives a spanner of stretch $1+O(\zeta)$
and weight at most
\[
  O\left((\chi/\zeta+\zeta^{-2})\log^{O(1)}(2/\zeta)\right)
                  \ell(N)=O(\eps^{-14})\ell(N),
\]
since $\zeta=\Theta(\eps^5)$ and the minimum spanning tree
weighs at most $\ell(N)$. Choose $c_0$ so the stretch is strictly
less than $1+\kappa/20$. By Lemma~\ref{lem:essential} the
spanner contains every chord. Now \eqref{eq:color} yields
\[
  \sum_{e\ {\rm useful}} g_e
   \le (1+16A/\eps^2)\sum_{e\in J_0}2w_e
   \le O(\eps^{-18})\ell(N).
\]
Thus \eqref{eq:V} is at most
$1/A+(O(\eps^{-18})-\Lambda\eps^{-20})\ell(N)$.
For all sufficiently large absolute $\Lambda$ this is at most
$\eps^2/4$, proving Lemma~\ref{lem:root}.
\end{proof}

\subsection{Computing the bound and choosing signs}\label{sec:choices}

\begin{lemma}\label{lem:opt}
For rational prizes, rational $\eps$ and a positive integer $\Lambda$,
one can compute a rational approximation to $V(\sigma)$ at any
partial assignment with additive error at most $\nu>0$.
The requested precision is given in unary as the least integer
$k\ge0$ with $2^{-k}\le\nu$. The algorithm is deterministic and
takes time polynomial in the bit length of the data, $1/\eps$
and $k=O(\log(2+1/\nu))$.
\end{lemma}

\begin{proof}
It suffices to use $2^{-\max\{1,k\}}$ as the tolerance throughout.
Each symbol has $O(\delta^{-1}\log(2A))$ grid points, all of
polynomial bit length by repeated rational multiplication.
The number of dyadic bins is polynomial in the bit length of
the smallest normalized prize and of $A$. Apart from
\eqref{eq:entropy} there are polynomially many linear, convex
quadratic and positive semidefinite constraints with rational
coefficients. Substitute the fixed-sign equalities, diagonals
and symmetries, omitting tautologies and testing triangles on
distinct triples. The resulting dimension $d_*$ is polynomial.
We have $N_{ij}\le2$, $D^a_{ij}\le N_{ij}$,
$|r_{af}|\le2A$, $|K_{ij}|\le1$ and $|z_e|\le8$, the last
bound by the singleton determinant inequality or the fixed-sign
equality. Thus $10A(1+d_*)$ is a valid outer radius about zero.

\paragraph{An interior point.}
Set $N_{ij}=1$ off the diagonal, $s_e=p_e/8$ and
$u_a=c_a=1/32$. Set free correlations $r_{af}=0$, and take
$D^a$ equal to $N/2$ except that its entry at the pair of its
own symbol, and the symmetric entry, are $3/8$. All semimetric
tests are strict on distinct indices. Since $q_a\le4$, the
own-symbol inequality in \eqref{eq:bessel} is strict even for
a fixed negative sign. In \eqref{eq:tangent} the left side is
$1/8$ and the right side zero. For each bin set
\[
      K=(1-\lambda)\ind\ind^\top+\lambda I,\qquad
      \lambda=\min(1,t)/8,\qquad z_e=0\quad(e\in U).
\]
The fixed $z_e$ are $\pm\lambda$. All remaining nontrivial
inequalities are strict. In particular \eqref{eq:entropy} has
slack at least $16\log 2>1$ for nonempty $F$, since
$\det(I+K_F)\ge1+\tr K_F$.

These choices give a computable inner radius $r_*>0$ with
polynomially many bits. Here are details. For each scalar
polynomial inequality divide half its positive slack by one
plus a bound for the gradient norm on the unit ball about the
center. One may use the sum of the absolute linear coefficients
plus twice the sum of the absolute quadratic coefficients times
one plus the maximum absolute center coordinate. For each
correlation matrix also restrict the radius to $\lambda/(4d_*+4)$
to preserve positive definiteness by the Frobenius norm bound.
On that ball the matrix gradient of $\log\det(I+K_F)$ has
Frobenius norm at most $\sqrt{2m}$, since the inverse has norm
at most one. The same bound on every subset and the quadratic
gradient bound for the free $z$ terms show that a further radius
restriction to $1/(1000(1+d_*+2m)^2)$ suffices. Take the
minimum of these radii and one. The exact finite tests have
rational slacks of polynomial bit length.

\paragraph{Separating the determinant inequalities.}
At a rational query point first test all explicit constraints.
Use a rational separating direction for a violated constraint,
obtained from its gradient or a rational vector of negative
quadratic form by symmetric elimination. For each bin remaining
to be tested consider the set function
\[
     f(F)=16\log\det(I+K_F)-\sum_{e\in F\cap U}z_e^2 .
\]
This is submodular. Indeed, principal log determinants of a
positive definite matrix have decreasing marginal gains. Adding
one index multiplies the determinant by its Schur complement,
the minimum quadratic form on the old and new indices with the
new coordinate fixed at one. This minimum decreases when the
old set grows. Adding disjoint pairs of indices preserves this
property, and the subtracted sum is modular.

For rational $0<\omega<1$ let $h=\omega/(16(m+1)^2)$. Compute
an integer $a(F)$ within one of $f(F)/h$ by approximating to
$1/4$ and rounding to the nearest integer, breaking ties
deterministically and setting $a(\varnothing)=0$. The determinant
is an exact positive rational of polynomial bit length. To
evaluate its logarithm, factor out a power of two and on
$1\le y\le2$ use
\[
       \log y=2\sum_{j\ge0}\frac1{2j+1}
                     \left(\frac{y-1}{y+1}\right)^{2j+1}.
\]
The ratio inside the power is at most $1/3$, including for
$\log 2$, giving the required precision in polynomial bit time.
Use the same evaluation rule at every call.

The integer function
\[
                  a(F)+2|F|(m-|F|)
\]
is submodular. For incomparable $X,Y$ the added term gives
slack $4|X\setminus Y||Y\setminus X|\ge4$, covering the four
rounding errors. For comparable sets the inequality is an
identity. Minimize this function exactly by \cite[Theorem~3.7]{IFF}.
The values have polynomial bit length. Its minimizer $F_*$ has
$f(F_*)\le\min_F f(F)+(2+m^2/2)h$. If $h a(F_*)<-2h$ we
have a certified violation, and the gradient of $f(F_*)$ as a
function of the program variables gives a central cut by
concavity. The gradient is rational, using $(I+K_{F_*})^{-1}$.
Otherwise $f(F)\ge-\omega$ for every $F$ in the bin. This
argument uses no exact comparison of logarithms.

\paragraph{Optimization precision.}
For clarity, write the linear objective as $L$ and choose a
polynomial-bit bound $M_*\ge1$ on $|L|$ throughout the outer
box above. We may assume $0<\nu<1$. To test a threshold $b$,
include $L\ge b$ and use the central-cut ellipsoid updates
of \cite[Theorem~3.2.1 and Lemma~3.2.10]{GLS}.
Use $\omega=\nu/(32M_*)$ in the preceding test.
If all tests pass at a query, mixing that point with the
interior point with weight $\omega/(1+\omega)$ on the latter
makes every constraint feasible by concavity of each $f(F)$.
Thus $V(\sigma)\ge b-\nu/16$. If instead the objective optimum
were at least $b+\nu/8$, the threshold set would contain a
ball of radius $\nu r_*/(16M_*)$, by mixing an optimizer with
the whole interior ball at weight $\nu/(16M_*)$. Stop with
the upper bound $V(\sigma)<b+\nu/8$ once the enclosing volume
falls below the volume of this ball. All central cuts preserve
the exact threshold set, and the logarithm of the ratio of
outer to target volume is polynomial. The rational updates have
polynomial bit complexity, as do the rational separating
directions by the determinant bounds on minors. Bisection from
$[-M_*,M_*]$ with these two possible answers shrinks the interval
to length at most $\nu$ in polynomially many tests. This proves
the claimed approximation.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:half}]
For the normalized step let $R_{\rm fix}$ be the symbols
already fixed positive. Consider
\[
    \Phi(\sigma)=p(R_{\rm fix})+\tfrac12 p(U)-V(\sigma)/\eps .
\]
The first two terms average exactly over either kind of move.
By Lemma~\ref{lem:midpoint} the average of the two child values
is at least the parent value. For each child estimate $V$ to
accuracy $\nu=\eps^2/(16m)$ and take the larger estimated $\Phi$.
Such estimates exist for real data by density of the rationals.
For rational data compute them by Lemma~\ref{lem:opt}.
This loses at most $2\nu/\eps$ per move. After at most
$m$ moves,
\[
            p(R)-V(\sigma_{\rm final})/\eps
             \ge\tfrac12-V(\varnothing)/\eps-\eps/8 .
\]
At the final assignment take a feasible solution of \eqref{eq:sdp}
within $\eps^2/4$ of the infimum and keep $J=\{e\in R:y_e<\eps\}$.
For rational data we compute this solution as in
Section~\ref{sec:deletion}.
The lost prize is at most
$(V(\sigma_{\rm final})+\eps^2/4)/\eps$. Thus, when
$\Lambda\ge\Lambda_0$, Lemma~\ref{lem:root} gives
$p(J)\ge1/2-\eps/4-\eps/8-\eps/4\ge1/2-\eps$.
Rescale to the original prizes. For every $\Lambda\ge1$ the
feasibility of the deletion program gives \eqref{eq:halfcut}
by the threshold defining $J$. The same cutoff works in both
cases. For rational data the $O(m)$ calls have polynomial input
length and need only $O(\log(2m/\eps))$ bits of precision.
\end{proof}

\subsection{Maintaining independence through all halvings}\label{sec:assembly}

\begin{proof}[Proof of Theorem~\ref{thm:prize}]
We prove \eqref{eq:ordered}. Write $P=p^\top x$ and $m_0=|E|$.
If $P=0$ return the empty set. For the halving steps discard
zero-mass and zero-prize symbols.
On the remaining list, passing to a subsequence never increases
the number of changes or the mass of the separated symbols.
If any remaining prize is at least $P$, take that singleton.
It is independent because its mass is positive, and its
separation requires at least one change.

Let $m$ be the remaining number of symbols. Set
\[
 h=\lceil\log_2(4m/\eta)\rceil,\qquad
 \bar x_e=2^{-h}\lfloor 2^h x_e\rfloor,\qquad
 n_e^{(h)}=2^h \bar x_e .
\]
Then $\bar x\in P(\cM)$ by downward closure and
$p^\top \bar x\ge(1-\eta/4)P$ since the loss is at most
$m2^{-h}P$. For $j=h,\ldots,1$ put
\[
       \eps_j=\frac{\eta}{16j^2},\qquad
       C_j=\Lambda\eps_j^{-20}.
\]
We maintain $n^{(j)}\in2^jP(\cM)$ integral. Let $O_j$ be the
symbols of odd multiplicity. If none are odd, halve exactly.
Otherwise apply Lemma~\ref{lem:half} to the sublist of $O_j$,
using the following moves.

\paragraph{Finding legal moves.}
Start with the current vector $v=n^{(j)}$ and $k=2^j$.
A sign on an odd coordinate adds that sign to $v_e$,
making it even. We keep $v\in kP(\cM)$ throughout.
A set $S$ is tight if $v(S)=k r_{\cM}(S)$. The tight sets
contain the empty set and are closed under intersection
and union, by rank submodularity. Fix a maximal chain up to
the largest tight set. No tight set separates two elements
in one successive difference of the chain. Indeed, intersecting
it with the larger chain set and adjoining the smaller would
insert a strictly intermediate tight set. Each difference
has even mass since $k$ is even. If it contains an odd entry
then it contains at least two. A unit transfer between these two odd
entries in either direction preserves every tight equality.
All other rank inequalities have integral slack at least one,
and neither decreasing coordinate can become negative. An
odd coordinate outside the largest tight set can instead be
changed by one in either direction by itself. This proves that
an allowed move exists until all coordinates are even.

We do not need to construct the chain. Test singletons and
pairs for feasibility in both directions, using submodular
minimization of $k r_{\cM}(S)-v'(S)$ for each proposed vector
$v'$ and checking nonnegativity. Ranks are found by greedy
independence queries. The integer submodular minimization
theorem \cite[Theorem~3.7]{IFF} applies. Once a move is
specified, choose its signs by the procedure of
Lemma~\ref{lem:half}. The next move may depend on this choice.

\paragraph{Deleting increments.}
At completion $v/2\in2^{j-1}P(\cM)$ has entries
$\lfloor n_e^{(j)}/2\rfloor+\ind_{\{e\in R\}}$.
Use the retained positive signs $J\subseteq R$ to set
\[
        n_e^{(j-1)}=\lfloor n_e^{(j)}/2\rfloor+
                                     \ind_{\{e\in J\}}.
\]
Downward closure proves the induction invariant. In particular
$n^{(0)}$ is the indicator of an independent set $I$.

\paragraph{Prize and all cuts.}
When $\Lambda\ge\Lambda_0$, \eqref{eq:halfprize} implies
\[
 p^\top n^{(j-1)}\ge\tfrac12 p^\top n^{(j)}-\eps_j p(O_j)
             \ge(1/2-\eps_j)p^\top n^{(j)} .
\]
Consequently
\[
 p(I)\ge (1-\eta/4)P\prod_{j=1}^h(1-2\eps_j)
      \ge (1-\eta/4)(1-\pi^2\eta/48)P\ge(1-\eta)P .
\]
For any $\Lambda\ge1$ and original string $s$, write $D=D(s)$.
Since $(1/2+\eps_j)/(1-\eps_j)\le1/2+2\eps_j$, the cut bound
\eqref{eq:halfcut} for the increments gives
\[
 n^{(j-1)}(D)\le(1/2+2\eps_j)n^{(j)}(D)
                    +\frac{C_j k(s)}{1-\eps_j}.
\]
The products of $1+4\eps_j$ are bounded by $\exp(\pi^2/24)$.
Iterating yields, simultaneously for all $s$,
\[
 |I\cap D|\le \exp(\pi^2/24)
     \left(\bar x(D)+k(s)\sum_{j=1}^h
               \frac{2^{1-j}\Lambda(16j^2/\eta)^{20}}{1-\eps_j}\right).
\]
The sum is $O(\Lambda\eta^{-20})$ since
$\sum_{j\ge1}2^{-j}j^{40}<\infty$.

\paragraph{Uniform choice of the constant.}
Try $\Lambda=1,2,4,\ldots$ through the first power at least $m_0$.
Take the first output meeting the prize threshold $(1-\eta)P$.
If the list includes a guess at least $\Lambda_0$, the first such
guess succeeds and is at most $2\Lambda_0$. Otherwise
$m_0<\Lambda_0$, and every set satisfies $|I\cap D|\le m_0 k(s)$
on the original list. If all guesses fail, take the maximum-prize
independent set on the original ground set by matroid greedy.
Its prize is at least $P$ because $x$ is fractionally
independent. Thus the procedure needs no numerical bound from
the light-spanner theorem and always satisfies \eqref{eq:ordered}.

There are $O(1+\log m_0)$ guesses and $O(\log(2m/\eta))$ levels,
with at most $m$ moves in each. The counts are binary integers
at most $2^h<8m/\eta$. The programs and feasibility tests have
polynomial bit complexity as established above, since
$1/\eps_j=16j^2/\eta$. No denominator expansion is used.
Together with the reference tree reduction this proves the
theorem for rational data. For real data the existence claim
follows by rational approximation in the polyhedron of feasible
$(x,p)$ and a subsequence with constant output. One may also
approximate $\eta$ by rationals in $(0,1)$. The bounds pass to the limit.
\end{proof}

\end{document}